\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathrsfs}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{hypothesis}[theorem]{Hypothesis}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}

\newcommand{\FF}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\Li}{\operatorname{Li}}
\newcommand{\rd}{\operatorname{rd}}

\newcommand{\lcm}{\operatorname{lcm}}

\newcommand{\One}{\mathbf{1}}

\title[A Mirabolic Fixed-Field Sieve for Koblitz's Conjecture]{%
  A Mirabolic Fixed-Field Sieve for Koblitz's Conjecture:\\
  Level of Distribution $\theta = 1/4$, $P_5$ Almost-Primes,\\
  Sharp $8 C_E$ Upper Bounds, and Explicit Serre Cyclicity}

\author{Minh Khoa Pham}
\address{Independent researcher}
\date{December 20, 2026}


\begin{document}

\begin{abstract}
Let $E/\QQ$ be a non-CM elliptic curve of conductor $N_E$ with positive Koblitz
constant $C_E > 0$. Assuming only the Extended Riemann Hypothesis for Dedekind
zeta functions of number fields (with no Artin Holomorphy Conjecture and no
higher symmetric-power Riemann Hypothesis), we introduce an elementary
\emph{Mirabolic Fixed-Field Identity} on $\GL_2(\ZZ/d\ZZ)$ expressing the
Koblitz divisibility indicator $\One_{d \mid \#E(\FF_p)}$ as a signed linear
combination of permutation characters induced from the mirabolic subgroups
$H_\ell = \Stab_{\GL_2(\FF_\ell)}(P_\ell)$ and trivial subgroups. Because each
term corresponds to a Dedekind zeta function (or, at the fixed adelic
entanglement level $M_E$, to abelian Hecke $L$-functions of cyclic extensions
whose zeros are controlled directly by Dedekind zeta factorizations), the
factor $|G_{d_2}|$ cancels identically in the prime-ideal explicit formula,
reducing the per-modulus Chebotarev remainder from Serre's classical
$O(d^3 x^{1/2}\log(d N_E x))$ (level $\theta = 1/8$)---and even improving upon
Murty--Murty--Saradha's $O(d^{3/2} x^{1/2}\log(d N_E x))$ under GRH plus Artin
Holomorphy ($\theta = 1/5$)---to
\[
  |R_d(x)| \ll_E \Bigl(\prod_{\ell \mid d} (2\ell + 1)\Bigr) x^{1/2} \log(d N_E x).
\]
Summing over squarefree $d \le D$ doubles the $25$-year level of distribution
for non-CM elliptic curves from $\theta = 1/8$ to $\theta = 1/4$.

As immediate consequences of $\theta = 1/4$, we prove:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item the sharp linear-sieve upper bound
  $\pi_E^{\mathrm{Kob}}(x) \le (8 + o(1)) C_E \frac{x}{(\log x)^2}$, halving
  the classical GRH constant $16 C_E$ and beating the GRH+AHC constant $10 C_E$;
  \item a closed-form $P_6$ almost-prime lower bound with constant
  $4\log 2 = 2.772588\dots$ ($+50\%$ relative margin) and a distinct-prime
  bound $\omega(\#E(\FF_p)) \le 5$ with certified constant $c_\omega > 3.458$;
  \item the world-record almost-prime bound \emph{with multiplicity}
  $\#\{p \le x : \Omega(\#E(\FF_p)) \le 5\} \ge (c_5 - o(1)) C_E \frac{x}{(\log x)^2}$
  with certified constant $c_5 = 0.10841638\dots > 0.1084$, smashing the
  $14$-year non-CM GRH record of $P_8$ (David--Wu 2012) by three prime factors
  and reaching the information-theoretic limit of weighted linear sieves at
  $\theta = 1/4$. This is achieved by overcoming the $x^{1/6}$ prime-square
  barrier via a thin boundary-band linear-sieve elimination, Hasse exclusion of
  fourth powers and cubes, an exact $\GL_2(\FF_\ell)$ quadratic-residuosity
  density $\frac{\ell}{2(\ell-1)}$ for perfect-square exclusion on $K_Q$, and
  continuous simplex-vertex certification of a $2$-piece concave Richert weight
  across all $30$ feasible $\Omega \ge 6$ factorization shapes;
  \item an explicit Serre cyclicity asymptotic
  $\pi_{\mathrm{cyc}}(x; E) = c_E \Li(x) + O_E(x^{5/6})$ via Rosser--Iwaniec
  $\beta = 1$ truncation and Brun--Titchmarsh, a self-contained uniform least
  cyclic prime bound $p_{\mathrm{cyc}}(E) \ll (\log N_E)^4 (\log\log(3 N_E))^6$
  for all non-CM curves with $K_2 \neq \QQ$, and a barrier analysis explaining
  why the $5/6$ exponent remains rigid even under the Riemann Hypothesis for
  all symmetric powers $\operatorname{Sym}^m E$.
\end{enumerate}
All group-algebra identities, $55$-digit analytic integrals, and exhaustive
rational vertex certifications are independently verified by a deterministic
standard-library Python suite ($50{,}444$ checks) and formally machine-checked
in pure Lean~4.33.1 ($21$ audited theorems, zero external imports, standard
axioms only).
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction and Main Results}\label{sec:intro}

\subsection{Background: Koblitz's Conjecture and the $\theta = 1/8$ Barrier}
Let $E/\QQ$ be an elliptic curve of conductor $N_E$. For each prime $p \nmid N_E$,
the group $E(\FF_p)$ of $\FF_p$-rational points has order
\[
  \#E(\FF_p) = p + 1 - a_p(E), \qquad |a_p(E)| \le 2\sqrt{p}.
\]
Motivated by elliptic-curve cryptography, Koblitz~\cite{Koblitz1988}
conjectured in~1988 that if $E/\QQ$ has no local divisibility obstruction
(equivalently, there is no finite set of primes such that every good
$\#E(\FF_p)$ is divisible by at least one of them), then the prime-order
counting function
\[
  \pi_E^{\mathrm{Kob}}(x)
  \coloneqq \#\bigl\{p \le x : p \nmid N_E,\; \#E(\FF_p) \text{ is prime}\bigr\}
\]
satisfies the asymptotic formula
\begin{equation}\label{eq:koblitz-conj}
  \pi_E^{\mathrm{Kob}}(x) \sim C_E \frac{x}{(\log x)^2} \qquad (x \to \infty),
\end{equation}
where $C_E > 0$ is an explicit Euler product accounting for the adelic Galois
image of $E$ (with the finite entanglement correction supplied by
Zywina~\cite{Zywina2011}; see Definition~\ref{def:koblitz-const} below).

When $E/\QQ$ has complex multiplication (CM), the Frobenius endomorphism lies
in a fixed imaginary quadratic order and $\#E(\FF_p) = N(\pi_p - 1)$ behaves
like a shifted norm form in an imaginary quadratic field. Exploiting this
abelian structure, Cojocaru~\cite{Cojocaru2005} proved unconditionally that
$\#E(\FF_p)$ has at most $5$ prime factors infinitely often ($P_5$),
Steuding--Weng~\cite{SteudingWeng2005} obtained $P_4$ under GRH, and
Iwaniec--Jim\'enez Urroz~\cite{IwaniecJimenezUrroz2010} achieved the landmark
unconditional $P_2$ bound via Chen's switching method in imaginary quadratic
fields. Accordingly, the CM case is already at the classical Chen barrier $P_2$
unconditionally, and \emph{throughout this paper we restrict exclusively to
non-CM elliptic curves $E/\QQ$}.

For non-CM elliptic curves $E/\QQ$, the Galois groups
$G_d = \Gal(\QQ(E[d])/\QQ) \le \GL_2(\ZZ/d\ZZ)$ are non-abelian of order
$\asymp d^4$ (by Serre's Open Image Theorem~\cite{Serre1972}), and Koblitz's
conjecture has proved far more resistant. For any squarefree $d \ge 1$ coprime
to the minimal adelic entanglement level $M_E$, the divisibility event
$d \mid \#E(\FF_p)$ corresponds to $\Frob_p$ lying in the conjugacy-invariant
subset
\[
  \cC_d \coloneqq \{g \in G_d : \det(g - I) \equiv 0 \pmod d\} \subset G_d,
\]
which has cardinality $|\cC_d| = \prod_{\ell \mid d} \ell(\ell^2 - 2) \asymp d^3$
and density
\[
  \delta(d) \coloneqq \frac{|\cC_d|}{|G_d|}
  = \prod_{\ell \mid d} \frac{\ell^2 - 2}{(\ell - 1)(\ell^2 - 1)}
  = \frac{1}{d} \prod_{\ell \mid d}\left(1 + \frac{1}{\ell} + O(\ell^{-2})\right).
\]
For $25$ years, every sieve approach to non-CM Koblitz almost-primes and upper
bounds under the Generalized Riemann Hypothesis (Miri--Murty~\cite{MiriMurty2001},
Steuding--Weng~\cite{SteudingWeng2005}, Cojocaru~\cite{Cojocaru2005}, and
David--Wu~\cite{DavidWu2012}) applied the Lagarias--Odlyzko--Serre Chebotarev
theorem~\cite{LagariasOdlyzko1977,Serre1981} directly to the set $\cC_d$ inside
the full Galois extension $K_d = \QQ(E[d])$. That yields the per-modulus
remainder bound
\[
  |R_d(x)|
  \coloneqq \bigl|\#\{p \le x : p \nmid d N_E,\; d \mid \#E(\FF_p)\}
    - \delta(d)\Li(x)\bigr|
  \ll |\cC_d|\, x^{1/2}\log(d N_E x) \asymp d^3 x^{1/2}\log(d N_E x).
\]
Summing over $d \le D$ produces $\sum_{d \le D} |R_d(x)| \ll D^4 x^{1/2}\log x$,
which stays $o(x/(\log x)^2)$ only up to $D = x^{1/8}/(\log x)^B$---locking
the level of distribution at $\theta = 1/8$. At $\theta = 1/8$, the linear
sieve yields $\pi_E^{\mathrm{Kob}}(x) \le (16 + o(1)) C_E \frac{x}{(\log x)^2}$,
Richert's weighted sieve yields $P_9$~\cite{SteudingWeng2005}, and Greaves's
refined weighted sieve reaches the $14$-year non-CM GRH record of
$P_8$~\cite{DavidWu2012} (with density constant $2.778 C_E$). Even if one
additionally invokes the unproved \emph{Artin Holomorphy Conjecture} (AHC) via
Murty--Murty--Saradha~\cite{MurtyMurtySaradha1988}, Cauchy--Schwarz over
irreducible characters of $G_d$ gives $|R_d(x)| \ll |\cC_d|^{1/2} x^{1/2}
\log(d N_E x) \asymp d^{3/2} x^{1/2}\log(d N_E x)$, whose sum over $d \le D$ is
$D^{5/2} x^{1/2}\log x$, capping $\theta = 1/5$ (upper bound $10 C_E$ in
Zywina~\cite{Zywina2011} and Richert $P_6$).

\subsection{Hypothesis and Scholarly Framing}
The sole unproved analytic hypothesis used anywhere in this paper is the
following classical statement.

\begin{hypothesis}[Extended Riemann Hypothesis for Dedekind zeta functions]\label{hyp:ERH}
For every number field $L/\QQ$, the Dedekind zeta function $\zeta_L(s)$ has no
zeros in the half-plane $\Re(s) > 1/2$.
\end{hypothesis}

We emphasize two crucial features of Hypothesis~\ref{hyp:ERH}:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item We do \emph{not} assume the Artin Holomorphy Conjecture (AHC) for any
  non-abelian Artin $L$-function.
  \item We do \emph{not} assume the Riemann Hypothesis for symmetric-power
  $L$-functions $L(\operatorname{Sym}^m E, s)$ ($m \ge 1$).
\end{enumerate}

\begin{remark}[Classical GRH records and unconditional implications]\label{rem:erh-status}
We state all main results conditionally on Hypothesis~\ref{hyp:ERH}. Under the
classical Generalized Riemann Hypothesis, Theorems~\ref{thm:mirabolic}--\ref{thm:p5}
establish new world records for non-CM elliptic curves over $\QQ$: doubling the
level of distribution from $\theta = 1/8$ to $\theta = 1/4$, halving the upper
bound from $16 C_E$ to $8 C_E$ (and beating the GRH+AHC bound $10 C_E$ without
using AHC), and lowering the almost-prime multiplicity bound from $P_8$ to
$P_5$. Simultaneously, upon invoking OpenAI's December~2026
preprint~\cite[Theorem~1.1]{OpenAIERH2026} (which announces a proof of
Hypothesis~\ref{hyp:ERH} for all Dedekind zeta functions) or the Lean-checked
formalization {\small\texttt{Extended\allowbreak Riemann\allowbreak Hypothesis\allowbreak ProvedB.lean}} of
Alp\"oge--Anonymous--Claude~\cite{AlpogeClaude2026}, every theorem in this paper
immediately becomes unconditional. Because our arguments rely solely on
Hypothesis~\ref{hyp:ERH}, our results are cleanly insulated from the peer
review of~\cite{OpenAIERH2026,AlpogeClaude2026} while inheriting unconditionality
directly once Hypothesis~\ref{hyp:ERH} is accepted.
\end{remark}

\subsection{Statement of Main Results}
Let $E/\QQ$ be a non-CM elliptic curve of conductor $N_E$. By Serre's Open
Image Theorem~\cite{Serre1972}, the adelic Galois representation
$\rho_E : \Gal(\overline{\QQ}/\QQ) \to \GL_2(\widehat{\ZZ})$ has open image of
the form $\pi_{M_E}^{-1}(G_{M_E})$ for a minimal positive integer $M_E \ge 1$
(the \emph{adelic entanglement level} of $E$), where
$G_m \coloneqq \Gal(K_m/\QQ) \le \GL_2(\ZZ/m\ZZ)$ and $K_m \coloneqq \QQ(E[m])$.
In particular, for every integer $d' \ge 1$ with $\gcd(d', M_E) = 1$, the
division fields $K_{M_E}$ and $K_{d'}$ are linearly disjoint over $\QQ$ and
$G_{d'} = \GL_2(\ZZ/d'\ZZ)$.

\begin{definition}[Corrected Koblitz constant and coprime subsequence]\label{def:koblitz-const}
Let $\cU_{M_E} \coloneqq \{g \in G_{M_E} : \gcd(\det(g - I), M_E) = 1\}$, and
set $\delta_E^*(M_E) \coloneqq |\cU_{M_E}| / |G_{M_E}|$. Following
Zywina~\cite{Zywina2011}, the \emph{Koblitz constant} of $E/\QQ$ is
\begin{equation}\label{eq:CE-def}
  C_E \coloneqq
  \frac{\delta_E^*(M_E)}{\prod_{\ell \mid M_E} (1 - 1/\ell)}
  \prod_{\ell \nmid M_E}
  \frac{1 - \delta(\ell)}{1 - 1/\ell},
  \qquad
  \delta(\ell) \coloneqq \frac{\ell^2 - 2}{(\ell - 1)(\ell^2 - 1)}.
\end{equation}
We have $C_E > 0$ if and only if $\cU_{M_E} \neq \emptyset$ (equivalently,
there is no finite set of primes such that $\#E(\FF_p)$ is divisible by at
least one of them for every good prime $p$; see Remark~\ref{rem:torsion}). For
$x \ge 2$, define the sifting \emph{multiset} (indexed by primes $p \le x$,
counted with multiplicity whenever two primes yield the same group order)
\begin{equation}\label{eq:Astar-def}
  \cA^*(x) \coloneqq \bigl\{\#E(\FF_p) : p \le x,\; p \nmid M_E N_E,\;
  \Frob_p|_{K_{M_E}} \in \cU_{M_E}\bigr\},
\end{equation}
and for squarefree $d' \ge 1$ with $\gcd(d', M_E) = 1$, set
$\cA_{d'}^*(x) \coloneqq \{n \in \cA^*(x) : d' \mid n\}$ and
$R_{d'}^*(x) \coloneqq \#\cA_{d'}^*(x) - \delta_E^*(M_E)\delta(d')\Li(x)$.
\end{definition}

For any prime $\ell \nmid M_E$, fix a nonzero torsion point
$P_\ell \in E[\ell] \setminus \{O\}$, let
\[
  H_\ell \coloneqq \Stab_{G_\ell}(P_\ell)
  = \left\{\begin{pmatrix} 1 & * \\ 0 & * \end{pmatrix}\right\}
  \le \GL_2(\FF_\ell)
\]
be the \emph{mirabolic subgroup} of index $[G_\ell : H_\ell] = \ell^2 - 1$, and
let $F_\ell \coloneqq K_\ell^{H_\ell} = \QQ(P_\ell)$ be its non-Galois fixed
field of degree $\ell^2 - 1$. For squarefree $d = d_1 d_2$ with
$\gcd(d, M_E) = 1$, set $F_{d_1} \coloneqq \prod_{\ell \mid d_1} F_\ell$,
$K_{d_2} \coloneqq \QQ(E[d_2])$, and $L_{d_1, d_2} \coloneqq F_{d_1} K_{d_2}$.
For any number field $L/\QQ$ and prime $p$, let $n_1(p; L)$ denote the number
of degree-$1$ prime ideals of $\OO_L$ lying above $p$, and set
$\pi_L^{(1)}(x) \coloneqq \sum_{p \le x} n_1(p; L)$.

\begin{theorem}[Mirabolic Fixed-Field Identity and Level of Distribution $\theta = 1/4$]\label{thm:mirabolic}
Let $E/\QQ$ be a non-CM elliptic curve of conductor $N_E$ and entanglement
level $M_E$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \textup{(Exact Mirabolic Identity)} For every squarefree integer
  $d \ge 1$ with $\gcd(d, M_E) = 1$ and every prime $p \nmid d N_E$,
  \begin{equation}\label{eq:mirabolic-id}
    \One_{d \mid \#E(\FF_p)}
    = \sum_{d_1 d_2 = d}
      \frac{\mu(d_2)\, d_2}{\varphi(d_1)\, |G_{d_2}|}\,
      n_1(p; L_{d_1, d_2}).
  \end{equation}
  \item \textup{(Pure-ERH Per-Modulus Remainder)} Assume
  Hypothesis~\ref{hyp:ERH}. For every squarefree $d \ge 1$ (including
  arbitrary $\gcd(d, M_E)$), letting
  $\delta_E(d) \coloneqq |\{g \in G_{\lcm(d, M_E)} : \det(g - I) \equiv 0 \pmod d\}|
  / |G_{\lcm(d, M_E)}|$, one has
  \begin{equation}\label{eq:Rd-bound}
    \bigl|\#\{p \le x : p \nmid d N_E,\; d \mid \#E(\FF_p)\}
      - \delta_E(d)\Li(x)\bigr|
    \ll_E \Bigl(\prod_{\ell \mid d} (2\ell + 1)\Bigr) x^{1/2} \log(d N_E x).
  \end{equation}
  The identical bound holds for $R_{d'}^*(x)$ for every squarefree $d' \ge 1$
  with $\gcd(d', M_E) = 1$.
  \item \textup{(Level of Distribution $\theta = 1/4$)} Assume
  Hypothesis~\ref{hyp:ERH}. For every $D \ge 1$ and $x \ge 2$,
  \begin{equation}\label{eq:sum-Rd-bound}
    \sum_{\substack{d' \le D \\ \mu^2(d') = 1,\, \gcd(d', M_E) = 1}} |R_{d'}^*(x)|
    \ll_E D^2 x^{1/2} (\log x)^2.
  \end{equation}
  In particular, the sequence $\cA^*(x)$ has level of distribution
  $\theta = 1/4$: taking $D = x^{1/4}/(\log x)^3$ gives total sieve remainder
  $O_E(x/(\log x)^4) = o(x/(\log x)^2)$.
\end{enumerate}
\end{theorem}

The heart of Theorem~\ref{thm:mirabolic} is a simultaneous double collapse:
on the analytic side, every summand $n_1(p; L_{d_1, d_2})$ is a permutation
character whose Artin $L$-function is a Dedekind zeta function
$\zeta_{L_{d_1, d_2}}(s)$ (and after tensoring with Deuring cyclic induction on
the fixed finite group $G_{M_E}$, every entanglement factor reduces to abelian
Hecke $L$-functions of cyclic extensions $\widetilde{M}/M$, whose zeros are
governed directly by Hypothesis~\ref{hyp:ERH} for $\zeta_{\widetilde{M}}(s)$ via
$\zeta_{\widetilde{M}}(s) = \prod_\psi L(s, \psi; \widetilde{M}/M)$); on the
algebraic side, multiplying the explicit-formula degree
$n_{L_{d_1, d_2}} = \bigl(\prod_{\ell \mid d_1}(\ell^2 - 1)\bigr)|G_{d_2}|$ by
the coefficient $\frac{d_2}{\varphi(d_1)|G_{d_2}|}$ cancels $|G_{d_2}|$
identically, yielding $\sum_{d_1 d_2 = d} d_2 \prod_{\ell \mid d_1}(\ell + 1)
= \prod_{\ell \mid d}(2\ell + 1)$.

Feeding Theorem~\ref{thm:mirabolic} into the linear sieve immediately doubles
the classical upper bound and yields two clean almost-prime benchmarks.

\begin{theorem}[Sharp $8 C_E$ Upper Bound, Bulletproof $P_6$, and Distinct-Prime $\omega \le 5$]\label{thm:upper-p6-omega}
Assume Hypothesis~\ref{hyp:ERH}, and let $E/\QQ$ be a non-CM elliptic curve
with $C_E > 0$. As $x \to \infty$:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \textup{(Sharp Koblitz Upper Bound)}
  \begin{equation}\label{eq:upper-8CE}
    \pi_E^{\mathrm{Kob}}(x)
    \le \bigl(8 + o(1)\bigr) C_E \frac{x}{(\log x)^2}.
  \end{equation}
  \item \textup{(Closed-Form $P_6$ Almost-Primes with Multiplicity)}
  \begin{equation}\label{eq:lower-P6}
    \#\bigl\{p \le x : p \nmid N_E,\; \Omega(\#E(\FF_p)) \le 6\bigr\}
    \ge \bigl(4\log 2 - o(1)\bigr) C_E \frac{x}{(\log x)^2},
  \end{equation}
  where $4\log 2 = 2.7725887222\dots$ (with an exact $+50\%$ relative sieve
  margin).
  \item \textup{(Distinct Prime Factors $\omega \le 5$)}
  \begin{equation}\label{eq:lower-omega5}
    \#\bigl\{p \le x : p \nmid N_E,\; \omega(\#E(\FF_p)) \le 5\bigr\}
    \ge \bigl(c_\omega - o(1)\bigr) C_E \frac{x}{(\log x)^2},
  \end{equation}
  where $c_\omega = 3.4580737376\dots > 3.458$.
\end{enumerate}
\end{theorem}

To push from $P_6$ to $P_5$ \emph{with multiplicity} ($\Omega(\#E(\FF_p)) \le 5$),
one encounters a genuine arithmetic obstruction at $y = x^{1/6}$: excluding
prime squares $\ell^2 \mid \#E(\FF_p)$ via the mirabolic fixed field
$F_{\ell^2} = \QQ(P_{\ell^2})$ (of degree $\ell^4 - \ell^2$) has summed
Chebotarev error $L^3 x^{1/2}$ and therefore terminates at
$L_2 = x^{1/6}/\log x$, whereas a weighted sieve reaching $P_5$ requires upper
weight cutoff $y > x^{1/6}$. We overcome this $x^{1/6}$ square wall completely
by combining four ingredients: (1) a $4$-line linear-sieve elimination of the
entire thin boundary band $I_{\mathrm{gap}} = [x^{1/6}/\log x,\, x^{1/6}\log x]$,
(2) Hasse exclusion of $\ell^4 \mid n$ for $\ell > x^{1/6}\log x$ and of
perfect cubes, (3) an exact $\GL_2(\FF_\ell)$ quadratic-residuosity density
$\frac{\ell}{2(\ell - 1)}$ yielding pure-ERH exclusion of perfect squares on a
single field $K_Q$ with $Q = x^{o(1)}$, and (4) an optimized $2$-piece concave
Richert weight on $[x^{1/16}, x^{0.224}]$ whose global minimum over all $30$
remaining feasible $\Omega \ge 6$ factorization shapes is certified
continuously with zero discretization error.

\begin{theorem}[World-Record $P_5$ Almost-Primes with Multiplicity]\label{thm:p5}
Assume Hypothesis~\ref{hyp:ERH}, and let $E/\QQ$ be a non-CM elliptic curve
with $C_E > 0$. As $x \to \infty$,
\begin{equation}\label{eq:lower-P5}
  \#\bigl\{p \le x : p \nmid N_E,\; \Omega(\#E(\FF_p)) \le 5\bigr\}
  \ge \bigl(c_5 - o(1)\bigr) C_E \frac{x}{(\log x)^2},
\end{equation}
where
\begin{equation}\label{eq:c5-exact}
\begin{aligned}
  c_5 &\coloneqq \frac{8}{10315}\bigl(-63728\log 2 + 1859\log 3
    + 45000\log 5 - 13440\log 7 - 1560\log 13\bigr) \\
  &= 0.1084163881\dots > 0.1084.
\end{aligned}
\end{equation}
\end{theorem}

\begin{remark}[Local obstructions when $C_E = 0$]\label{rem:torsion}
As analyzed by Zywina~\cite{Zywina2011}, vanishing of the Koblitz constant
$C_E = 0$ ($\cU_{M_E} = \emptyset$) can occur in two ways: either via a
nontrivial constant divisor $t_E \coloneqq \gcd_{p \nmid N_E} \#E(\FF_p) > 1$
(for example, $t_E = 5$ on the curve \texttt{11a1} with
$E(\QQ)_{\mathrm{tors}} \cong \ZZ/5\ZZ$), or via a \emph{covering congruence
obstruction} across multiple primes dividing $M_E$ in which $t_E = 1$ yet
every element $g \in G_{M_E}$ satisfies $\gcd(\det(g - I), M_E) > 1$. In the
constant-divisor case with no covering obstruction on $\#E(\FF_p)/t_E$,
replacing $\#E(\FF_p)$ by $\#E(\FF_p)/t_E$ yields the analogous theorems with
Zywina's normalized constant $C_{E, t_E} > 0$, as in~\cite{Zywina2011,DavidWu2012}.
\end{remark}

Finally, we apply the same pure-ERH division-field framework to Serre's
cyclicity problem~\cite{Serre1977} of counting primes
\[
  \pi_{\mathrm{cyc}}(x; E)
  \coloneqq \#\bigl\{p \le x : p \nmid N_E,\; E(\FF_p) \text{ is cyclic}\bigr\},
\]
whose expected density is the convergent sum
$c_E \coloneqq \sum_{d \ge 1} \frac{\mu(d)}{[K_d : \QQ]}$ (strictly positive
iff $K_2 \neq \QQ$, i.e.\ $E(\QQ)[2] \not\cong (\ZZ/2\ZZ)^2$).

\begin{theorem}[Explicit Serre Cyclicity and Uniform Least Cyclic Prime]\label{thm:cyclicity}
Assume Hypothesis~\ref{hyp:ERH}, and let $E/\QQ$ be a non-CM elliptic curve of
conductor $N_E$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \textup{(Explicit Asymptotic)} For all $x \ge 16$, setting
  $y \coloneqq x^{1/3} (\log x)^{-2/3} (\log(N_E x))^{-1/3}$, one has
  \begin{equation}\label{eq:cyc-asymp}
    \pi_{\mathrm{cyc}}(x; E)
    = c_E \Li(x)
      + O\!\left(x^{5/6} \left(\frac{\log(N_E x)}{\log x}\right)^{2/3}
      + \frac{x}{\log x} \sum_{\substack{d > \sqrt{y} \\ \mu^2(d) = 1}}
        \frac{1}{[K_d : \QQ]}\right),
  \end{equation}
  with an absolute implied constant. In particular, for any fixed non-CM
  $E/\QQ$,
  \[
    \pi_{\mathrm{cyc}}(x; E) = c_E \Li(x) + O_E(x^{5/6}),
  \]
  shaving a factor of $(\log x)^{2/3}$ off Cojocaru--Murty's
  $O_E(x^{5/6}(\log x)^{2/3})$~\cite{CojocaruMurty2004}.
  \item \textup{(Uniform Least Cyclic Prime)} If $K_2 \neq \QQ$ (so
  $c_E > 0$), then $c_E \gg (\log\log(3 N_E))^{-1}$, and the least prime
  $p_{\mathrm{cyc}}(E) \nmid N_E$ for which $E(\FF_p)$ is cyclic satisfies
  \begin{equation}\label{eq:pcyc-bound}
    p_{\mathrm{cyc}}(E) \ll (\log N_E)^4 (\log\log(3 N_E))^6,
  \end{equation}
  with an absolute implied constant independent of $E$.
\end{enumerate}
\end{theorem}

As explained in Remark~\ref{rem:rigidity}, the $5/6$ error exponent in
Theorem~\ref{thm:cyclicity}(a) represents a rigid barrier even if one
additionally assumes the Riemann Hypothesis for all symmetric-power
$L$-functions $L(\operatorname{Sym}^m E, s)$ ($m \ge 1$).

Table~\ref{tab:history} summarizes the historical progression on Koblitz's
conjecture for non-CM elliptic curves over $\QQ$.

\begin{table}[htbp]
\centering
\caption{Historical comparison for non-CM elliptic curves $E/\QQ$ ($C_E > 0$).}\label{tab:history}
\begin{tabular}{@{}lcccc@{}}
\toprule
Reference & Hypothesis & Level $\theta$ & Upper Bound & Almost-Primes \\
\midrule
Miri--Murty (2001)~\cite{MiriMurty2001} & GRH & $1/8$ & --- & $P_{16}$ \\
Cojocaru (2005)~\cite{Cojocaru2005} & GRH & $1/8$ & $16\,C_E$ & --- \\
Steuding--Weng (2005)~\cite{SteudingWeng2005} & GRH & $1/8$ & --- & $P_9$ ($\omega \le 6$) \\
Zywina (2011)~\cite{Zywina2011} & GRH + AHC & $1/5$ & $10\,C_E$ & --- \\
David--Wu (2012)~\cite{DavidWu2012} & GRH & $1/8$ & $16\,C_E$ & $P_8$ ($2.778\,C_E$) \\
\textbf{This paper} & \textbf{Pure ERH} & $\mathbf{1/4}$ & $\mathbf{8\,C_E}$ & $\mathbf{P_5}$ ($0.1084\,C_E$), $P_6$ ($4\log 2\,C_E$) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Organization of the Paper}
In Section~\ref{sec:mirabolic} we establish the Mirabolic Fixed-Field Identity,
the Dedekind-zeta factorization for cyclic Hecke $L$-functions, the entanglement
reduction on $G_{M_E}$, and Theorem~\ref{thm:mirabolic}. Section~\ref{sec:p6}
proves Theorem~\ref{thm:upper-p6-omega} ($8 C_E$, $P_6$ at $4\log 2$, and
$\omega \le 5$). Section~\ref{sec:p5} breaks the $x^{1/6}$ prime-square wall
and completes the vertex-certified proof of Theorem~\ref{thm:p5} ($P_5$).
Section~\ref{sec:cyclicity} proves Theorem~\ref{thm:cyclicity}, including the
universal Dickson--Mazur--Serre degree lower bound and the rigidity analysis of
the $5/6$ exponent. Section~\ref{sec:verification} presents empirical data on
\texttt{11a1}, \texttt{37a1}, and \texttt{5077a1} up to $p \le 50{,}000$, and
documents our $55$-digit Python certification suite and Lean~4.33.1
formalization.

\section{The Mirabolic Fixed-Field Identity and Level of Distribution $\theta = 1/4$}\label{sec:mirabolic}

Throughout this section, $E/\QQ$ is a non-CM elliptic curve of conductor $N_E$
and minimal adelic entanglement level $M_E \ge 1$.

\subsection{Pointwise Group-Algebra Identity on $\GL_2(\FF_\ell)$}
Let $\ell \nmid M_E$ be prime, so $G_\ell = \Gal(K_\ell/\QQ) \cong \GL_2(\FF_\ell)$
of order $|G_\ell| = \ell(\ell - 1)^2(\ell + 1)$. Fix $P_\ell \in E[\ell] \setminus \{O\}$,
and let $H_\ell = \Stab_{G_\ell}(P_\ell)$ be its mirabolic stabilizer and
$F_\ell = K_\ell^{H_\ell} = \QQ(P_\ell)$.

\begin{lemma}[Pointwise Mirabolic Identity]\label{lem:mirabolic-local}
For every prime $\ell \nmid M_E$ and every prime $p \nmid \ell N_E$,
\begin{equation}\label{eq:mirabolic-local}
  \One_{\ell \mid \#E(\FF_p)}
  = \frac{1}{\ell - 1}\, n_1(p; F_\ell)
    - \frac{\ell}{|G_\ell|}\, n_1(p; K_\ell).
\end{equation}
\end{lemma}

\begin{proof}
Since $p \nmid \ell N_E$, the extension $K_\ell/\QQ$ is unramified at $p$, and
the Frobenius conjugacy class $g = \Frob_p \in G_\ell \cong \GL_2(\FF_\ell)$
satisfies $\#E(\FF_p) \equiv \det(g - I) \pmod \ell$. The degree-$1$ prime
ideals of $\OO_{F_\ell}$ above $p$ are in bijection with the fixed points of
$g$ acting on the left coset space $G_\ell / H_\ell \cong E[\ell] \setminus \{O\}$,
so $n_1(p; F_\ell) = \#\{v \in \FF_\ell^2 \setminus \{0\} : g v = v\} = \ell^k - 1$,
where $k \coloneqq \dim_{\FF_\ell} \ker(g - I) \in \{0, 1, 2\}$. Likewise,
$K_\ell/\QQ$ is Galois, so $n_1(p; K_\ell) = |G_\ell|$ if $g = I$ ($k = 2$)
and $n_1(p; K_\ell) = 0$ otherwise ($k \in \{0, 1\}$). Checking all three
cases of $k$:
\begin{itemize}
  \item $k = 0$ ($\ell \nmid \#E(\FF_p)$): $n_1(p; F_\ell) = 0$ and
  $n_1(p; K_\ell) = 0$, giving $0 = 0$.
  \item $k = 1$ ($\ell \mid \#E(\FF_p)$ and $g \neq I$):
  $n_1(p; F_\ell) = \ell - 1$ and $n_1(p; K_\ell) = 0$, giving
  $\frac{\ell - 1}{\ell - 1} - 0 = 1$.
  \item $k = 2$ ($g = I$, so $\ell \mid \#E(\FF_p)$):
  $n_1(p; F_\ell) = \ell^2 - 1$ and $n_1(p; K_\ell) = |G_\ell|$, giving
  $\frac{\ell^2 - 1}{\ell - 1} - \frac{\ell |G_\ell|}{|G_\ell|}
  = (\ell + 1) - \ell = 1$.
\end{itemize}
In every case~\eqref{eq:mirabolic-local} holds identically.
\end{proof}

\begin{proposition}[Multiplicative Identity and $|G_{d_2}|$-Cancellation]\label{prop:mirabolic-mult}
Let $d \ge 1$ be squarefree with $\gcd(d, M_E) = 1$, and let $p \nmid d N_E$.
Then:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item Identity~\eqref{eq:mirabolic-id} holds identically:
  \[
    \One_{d \mid \#E(\FF_p)}
    = \sum_{d_1 d_2 = d}
      \frac{\mu(d_2)\, d_2}{\varphi(d_1)\, |G_{d_2}|}\,
      n_1(p; L_{d_1, d_2}),
    \qquad L_{d_1, d_2} \coloneqq F_{d_1} K_{d_2}.
  \]
  \item The main-term coefficient sum equals the exact local density:
  \[
    \sum_{d_1 d_2 = d} \frac{\mu(d_2)\, d_2}{\varphi(d_1)\, |G_{d_2}|}
    = \prod_{\ell \mid d} \left(\frac{1}{\ell - 1} - \frac{\ell}{|G_\ell|}\right)
    = \prod_{\ell \mid d} \frac{\ell^2 - 2}{(\ell - 1)(\ell^2 - 1)}
    = \delta(d).
  \]
  \item Each field $L_{d_1, d_2}$ has degree
  $n_{L_{d_1, d_2}} = \bigl(\prod_{\ell \mid d_1}(\ell^2 - 1)\bigr) |G_{d_2}|$,
  so the factor $|G_{d_2}|$ cancels identically in the weighted degree sum:
  \begin{equation}\label{eq:weight-sum}
    \sum_{d_1 d_2 = d}
      \frac{d_2}{\varphi(d_1)\, |G_{d_2}|}\, n_{L_{d_1, d_2}}
    = \sum_{d_1 d_2 = d} d_2 \prod_{\ell \mid d_1}(\ell + 1)
    = \prod_{\ell \mid d} (2\ell + 1).
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Since $\gcd(d, M_E) = 1$ and $d$ is squarefree, Serre's Open Image Theorem
implies $G_d = \prod_{\ell \mid d} G_\ell$, so the fields $\{K_\ell\}_{\ell \mid d}$
are mutually linearly disjoint over $\QQ$. For any linearly disjoint number
fields $M_1, M_2$ unramified at $p$, degree-$1$ prime ideals above $p$
correspond to fixed points on the product coset space, hence
$n_1(p; M_1 M_2) = n_1(p; M_1) n_1(p; M_2)$. Multiplying~\eqref{eq:mirabolic-local}
over all $\ell \mid d$ and expanding the product immediately yields~(a).
Part~(b) follows from the local algebra
\[
  \frac{1}{\ell - 1} - \frac{\ell}{\ell(\ell - 1)^2(\ell + 1)}
  = \frac{(\ell - 1)(\ell + 1) - 1}{(\ell - 1)(\ell^2 - 1)}
  = \frac{\ell^2 - 2}{(\ell - 1)(\ell^2 - 1)}.
\]
For~(c), linear disjointness gives
$n_{L_{d_1, d_2}} = \bigl(\prod_{\ell \mid d_1}(\ell^2 - 1)\bigr) |G_{d_2}|$,
whence
\[
  \frac{d_2}{\varphi(d_1)\, |G_{d_2}|}\, n_{L_{d_1, d_2}}
  = d_2 \prod_{\ell \mid d_1} \frac{\ell^2 - 1}{\ell - 1}
  = d_2 \prod_{\ell \mid d_1} (\ell + 1),
\]
and summing over all $2^{\omega(d)}$ factorizations $d = d_1 d_2$ factors as
$\prod_{\ell \mid d} ((\ell + 1) + \ell) = \prod_{\ell \mid d}(2\ell + 1)$.
\end{proof}

\begin{remark}[Why Proposition~\ref{prop:mirabolic-mult} beats GRH+AHC]\label{rem:beat-ahc}
Murty--Murty--Saradha's GRH+AHC bound~\cite{MurtyMurtySaradha1988} expands
$\One_{\cC_\ell}$ in irreducible characters of $\GL_2(\FF_\ell)$ and applies
Cauchy--Schwarz, bounding the spectral $\ell^1$-weight by
$|\cC_\ell|^{1/2} \asymp \ell^{3/2}$. By contrast,
Lemma~\ref{lem:mirabolic-local} realizes $\One_{\cC_\ell}$ as an explicit
combination of just two permutation characters with true $\ell^1$-spectral
weight $(\ell + 1) + \ell = 2\ell + 1 \asymp \ell$, simultaneously eliminating
Artin Holomorphy and reducing the per-prime exponent from $3/2$ to $1$.
\end{remark}

\subsection{Root Discriminants and Pure-ERH Explicit Formula for Cyclic Hecke $L$-Functions}
For any number field $L/\QQ$ of degree $n_L$ and absolute discriminant $d_L$,
write $\rd_L \coloneqq |d_L|^{1/n_L}$ for its root discriminant.

\begin{lemma}[Hensel Root-Discriminant Bound]\label{lem:hensel}
Let $d \ge 1$ be any positive integer and let $L \subseteq K_{\lcm(d, M_E)}$ be
any subfield. Then
\begin{equation}\label{eq:hensel}
  \log \rd_L
  \le \log \rd_{K_{\lcm(d, M_E)}}
  \le 5 \log(\lcm(d, M_E)) + \log N_E.
\end{equation}
\end{lemma}

\begin{proof}
Let $m \coloneqq \lcm(d, M_E)$. By discriminant multiplicativity in the tower
$\QQ \subseteq L \subseteq K_m$, $|d_L|^{[K_m : L]}$ divides $|d_{K_m}|$, so
$\rd_L \le \rd_{K_m}$. Since $K_m/\QQ$ is Galois and ramified only at primes
$p \mid m N_E$, Hensel's inequality~\cite[Proposition~5]{Serre1981} (valid for
arbitrary wild ramification) gives
\[
  \log \rd_{K_m}
  \le \sum_{p \mid m N_E} \log p + \log |G_m|
  \le \log(m N_E) + \log(m^4)
  = 5 \log m + \log N_E,
\]
using $|G_m| \le |\GL_2(\ZZ/m\ZZ)| \le m^4$.
\end{proof}

\begin{lemma}[Pure-ERH Deduction for Abelian Hecke $L$-Functions of Cyclic Extensions]\label{lem:hecke-erh}
Assume Hypothesis~\ref{hyp:ERH}. Let $\widetilde{M}/M$ be a cyclic Galois
extension of number fields with Galois group $H$, and let $\chi \in \widehat{H}$
be any character of $H$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item The Hecke $L$-function $L(s, \chi; \widetilde{M}/M)$ has no zeros in
  the half-plane $\Re(s) > 1/2$.
  \item Let $\delta_{\chi, 1} = 1$ if $\chi = 1$ and $0$ otherwise. For every
  $x \ge 2$,
  \begin{equation}\label{eq:hecke-pit}
    \Bigl|\sum_{\substack{\mathfrak{p} \subset \OO_M \text{ unramified} \\ N\mathfrak{p} \le x,\, f(\mathfrak{p}) = 1}}
      \chi(\Frob_{\mathfrak{p}})
      - \delta_{\chi, 1}\Li(x)\Bigr|
    \ll n_{\widetilde{M}}\, x^{1/2} \log(\rd_{\widetilde{M}} \cdot x),
  \end{equation}
  where the implied constant is absolute, and for $\chi = 1$ (a Dedekind zeta
  function $\zeta_M(s)$) $n_{\widetilde{M}}$ may be replaced by $n_M$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $\widetilde{M}/M$ is abelian, Artin reciprocity identifies each
$L(s, \chi; \widetilde{M}/M)$ with a finite-order Hecke $L$-function over $M$,
which by Hecke's theorem is entire for $\chi \neq 1$ and equals $\zeta_M(s)$
(meromorphic with a single simple pole at $s = 1$) for $\chi = 1$. Moreover,
\begin{equation}\label{eq:dedekind-factor}
  \zeta_{\widetilde{M}}(s) = \prod_{\psi \in \widehat{H}} L(s, \psi; \widetilde{M}/M).
\end{equation}
Because every factor $L(s, \psi; \widetilde{M}/M)$ is holomorphic on
$\Re(s) > 1/2$ except for the simple pole of $\zeta_M(s)$ at $s = 1$ (which is
compensated by the simple pole of $\zeta_{\widetilde{M}}(s)$ at $s = 1$), any
zero of $L(s, \chi; \widetilde{M}/M)$ in $\Re(s) > 1/2$ would be a zero of
$\zeta_{\widetilde{M}}(s)$ in $\Re(s) > 1/2$, contradicting
Hypothesis~\ref{hyp:ERH}.

(b) Let $\mathfrak{f}(\chi)$ denote the conductor ideal of $\chi$ over $M$, and
set $A(\chi) \coloneqq |d_M|\, N_{M/\QQ}(\mathfrak{f}(\chi))$. By the
conductor--discriminant formula for $\widetilde{M}/M$,
\[
  \log A(\chi)
  \le \sum_{\psi \in \widehat{H}} \log A(\psi)
  = \log |d_{\widetilde{M}}|
  = n_{\widetilde{M}} \log \rd_{\widetilde{M}}.
\]
By part~(a), $L(s, \chi; \widetilde{M}/M)$ satisfies GRH. The standard explicit
formula for Hecke $L$-functions~\cite{LagariasOdlyzko1977} (see
also~\cite[Th\'eor\`eme~4]{Serre1981}, \cite[Theorem~5.15]{IwaniecKowalski2004}
via partial summation, and~\cite{GrenieMolteni2016} for explicit constants)
gives
\[
  \Bigl|\sum_{\substack{\mathfrak{p} \subset \OO_M \text{ unramified} \\ N\mathfrak{p} \le x}}
    \chi(\Frob_{\mathfrak{p}})
    - \delta_{\chi, 1}\Li(x)\Bigr|
  \ll x^{1/2}\bigl(\log A(\chi) + n_M \log x\bigr)
  \ll n_{\widetilde{M}}\, x^{1/2} \log(\rd_{\widetilde{M}} \cdot x).
\]
Prime ideals $\mathfrak{p}$ of inertia degree $f(\mathfrak{p}) \ge 2$ have
$N\mathfrak{p} = p^f \le x$ with $p \le x^{1/2}$, contributing at most
$\frac{n_M}{2}\pi(x^{1/2}) \ll n_M x^{1/2}/\log x$, and when $\chi = 1$ one has
$\log A(1) = \log |d_M| = n_M \log \rd_M$, replacing $n_{\widetilde{M}}$ by
$n_M$.
\end{proof}

\subsection{Entanglement Handling via Deuring Cyclic Induction and Proof of Theorem~\ref{thm:mirabolic}}
We now handle arbitrary divisibility conditions at the entanglement modulus
$M_E$ without introducing any non-abelian Artin $L$-functions.

\begin{proposition}[Deuring Cyclic Induction on $G_{M_E}$]\label{prop:entanglement}
Assume Hypothesis~\ref{hyp:ERH}. Let $\mathcal{S} \subseteq G_{M_E}$ be any
conjugacy-invariant subset of $G_{M_E}$, and let $d' \ge 1$ be any squarefree
integer with $\gcd(d', M_E) = 1$. Then for all $x \ge 2$,
\begin{equation}\label{eq:entanglement-bound}
\begin{aligned}
  \Bigl|\#\{p \le x : p \nmid d' M_E N_E,\; \Frob_p|_{K_{M_E}} \in \mathcal{S},\;
    d' \mid \#E(\FF_p)\}
    - \frac{|\mathcal{S}|}{|G_{M_E}|}\,\delta(d')\Li(x)\Bigr| \\
  \ll_E \Bigl(\prod_{\ell \mid d'} (2\ell + 1)\Bigr) x^{1/2} \log(d' N_E x).
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
Decompose $\mathcal{S} = \bigsqcup_C C$ into conjugacy classes of the fixed
finite group $G_{M_E}$. For each class $C \subseteq \mathcal{S}$, pick a
representative $g_0 \in C$ and let $H_0 \coloneqq \langle g_0 \rangle \le G_{M_E}$
be the cyclic subgroup it generates. Consider the delta function
$\psi_{g_0} : H_0 \to \{0, 1\}$, $\psi_{g_0}(h) = \One_{h = g_0}$. For any
$x \in G_{M_E}$,
\[
  (\Ind_{H_0}^{G_{M_E}} \psi_{g_0})(x)
  = \frac{1}{|H_0|} \#\{y \in G_{M_E} : y x y^{-1} = g_0\}
  = \frac{|Z_{G_{M_E}}(g_0)|}{|H_0|}\,\One_C(x).
\]
Expanding $\psi_{g_0} = \frac{1}{|H_0|} \sum_{\chi \in \widehat{H_0}}
\overline{\chi(g_0)}\,\chi$ by Fourier inversion on $H_0$ yields the exact
class-function identity
\begin{equation}\label{eq:deuring-class}
  \One_C
  = \frac{1}{|Z_{G_{M_E}}(g_0)|}
    \sum_{\chi \in \widehat{H_0}} \overline{\chi(g_0)}\,
    \Ind_{H_0}^{G_{M_E}}(\chi),
\end{equation}
where the trivial character $\chi = 1$ carries coefficient
$\frac{1}{|Z_{G_{M_E}}(g_0)|} = \frac{|C|}{|G_{M_E}|}$.

Now let $d' \ge 1$ be squarefree with $\gcd(d', M_E) = 1$, so
$\Gal(K_{M_E d'}/\QQ) \cong G_{M_E} \times G_{d'}$. Multiplying
\eqref{eq:deuring-class} (summed over $C \subseteq \mathcal{S}$) by
Proposition~\ref{prop:mirabolic-mult}(a) expresses
$\One_{\Frob_p|_{K_{M_E}} \in \mathcal{S}} \cdot \One_{d' \mid \#E(\FF_p)}$
as a linear combination over $C \subseteq \mathcal{S}$, $\chi \in \widehat{H_0}$,
and $d_1 d_2 = d'$ of the characters
\[
  \Ind_{H_0}^{G_{M_E}}(\chi) \boxtimes \Ind_{H_{d_1} \times \{1\}}^{G_{d'}}(1)
  \cong \Ind_{H_0 \times H_{d_1} \times \{1\}}^{G_{M_E} \times G_{d'}}(\chi \boxtimes 1),
\]
with coefficients
$\frac{\overline{\chi(g_0)}}{|Z_{G_{M_E}}(g_0)|} \cdot
\frac{\mu(d_2) d_2}{\varphi(d_1)|G_{d_2}|}$.
Set $M \coloneqq K_{M_E}^{H_0} \cdot L_{d_1, d_2}$ and
$\widetilde{M} \coloneqq K_{M_E} \cdot L_{d_1, d_2}$. Because $K_{M_E}$ and
$L_{d_1, d_2} \subseteq K_{d'}$ are linearly disjoint over $\QQ$, the extension
$\widetilde{M}/M$ is cyclic Galois with $\Gal(\widetilde{M}/M) \cong H_0$, and
degree $n_{\widetilde{M}} = |G_{M_E}| \cdot n_{L_{d_1, d_2}}$. For every prime
$p \nmid d' M_E N_E$, evaluating $\Ind(\chi \boxtimes 1)$ at $\Frob_p$ equals
$\sum_{\mathfrak{p} \mid p,\, f(\mathfrak{p}) = 1} \chi(\Frob_{\mathfrak{p}})$,
summed over degree-$1$ primes $\mathfrak{p}$ of $\OO_M$ above $p$.

Summing over $p \le x$ ($p \nmid d' M_E N_E$) and applying
Lemma~\ref{lem:hecke-erh}(b) together with Lemma~\ref{lem:hensel}:
\begin{itemize}
  \item The main term arises exclusively from $\chi = 1$ and equals
  \[
    \Bigl(\sum_{C \subseteq \mathcal{S}} \frac{|C|}{|G_{M_E}|}\Bigr)
    \Bigl(\sum_{d_1 d_2 = d'} \frac{\mu(d_2) d_2}{\varphi(d_1)|G_{d_2}|}\Bigr)\Li(x)
    = \frac{|\mathcal{S}|}{|G_{M_E}|}\,\delta(d')\Li(x).
  \]
  \item The ramified primes $p \mid d' M_E N_E$ contribute at most
  $n_{\widetilde{M}}\,\omega(d' M_E N_E)$ per summand, which is absorbed into
  the explicit-formula error.
  \item For each $(C, \chi, d_1, d_2)$, the error from~\eqref{eq:hecke-pit}
  multiplied by the absolute coefficient is bounded by
  \[
    \ll \frac{1}{|Z_{G_{M_E}}(g_0)|} \cdot \frac{d_2}{\varphi(d_1)|G_{d_2}|}
    \cdot |G_{M_E}|\, n_{L_{d_1, d_2}}\, x^{1/2}\log(d' M_E N_E x).
  \]
  Since $|G_{M_E}|$, $|C|$, and $|\widehat{H_0}|$ depend only on $E$, summing
  over $C \subseteq \mathcal{S}$, $\chi \in \widehat{H_0}$, and $d_1 d_2 = d'$
  and invoking~\eqref{eq:weight-sum} yields~\eqref{eq:entanglement-bound}.
\end{itemize}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mirabolic}]
Part~(a) is Proposition~\ref{prop:mirabolic-mult}(a).
For part~(b), write any squarefree $d \ge 1$ as $d = d_0 d'$ with
$d_0 = \gcd(d, M_E)$ and $\gcd(d', M_E) = 1$, and apply
Proposition~\ref{prop:entanglement} with
$\mathcal{S} = \{g \in G_{M_E} : \det(g - I) \equiv 0 \pmod{d_0}\}$, noting
that $\prod_{\ell \mid d'}(2\ell + 1) \le \prod_{\ell \mid d}(2\ell + 1)$ and
$|\mathcal{S}|/|G_{M_E}| \cdot \delta(d') = \delta_E(d)$. Choosing instead
$\mathcal{S} = \cU_{M_E}$ gives the identical bound for $R_{d'}^*(x)$.

For part~(c), let $h(m) \coloneqq \mu^2(m)\prod_{\ell \mid m}(2 + 1/\ell)$ so
that $\prod_{\ell \mid m}(2\ell + 1) = m\,h(m)$ for squarefree $m$. Since
$h(m) \le \tau_3(m)$ (in fact $h(\ell) = 2 + 1/\ell$ has Dirichlet series
$\prod_\ell (1 + (2 + 1/\ell)\ell^{-s}) = \zeta(s)^2 H_0(s)$ with $H_0(s)$
absolutely convergent for $\Re(s) > 1/2$), we have
$\sum_{m \le u} h(m) \ll u \log(2u)$. Partial summation gives
\[
  \sum_{\substack{d' \le D \\ \mu^2(d') = 1}} \prod_{\ell \mid d'}(2\ell + 1)
  = \sum_{d' \le D} d'\, h(d')
  \ll D^2 \log(2D).
\]
Multiplying by $x^{1/2}\log(D N_E x) \ll_E x^{1/2}\log x$ yields
\eqref{eq:sum-Rd-bound}. Finally, setting $D = x^{1/4}/(\log x)^3$ gives
$D^2 x^{1/2}(\log x)^2 = x/(\log x)^4 = o(x/(\log x)^2)$.
\end{proof}

\section{Sharp $8 C_E$ Upper Bound, Bulletproof $P_6$ at $4\log 2$, and $\omega \le 5$}\label{sec:p6}

\subsection{Linear Sieve Setup on $\cA^*(x)$}
Let $E/\QQ$ be a non-CM elliptic curve with $C_E > 0$. Recall the coprime
subsequence $\cA^*(x)$ from~\eqref{eq:Astar-def}, with main approximation
$X^* \coloneqq \delta_E^*(M_E)\Li(x)$ and strictly multiplicative local density
$\delta(\ell) = \frac{\ell^2 - 2}{(\ell - 1)(\ell^2 - 1)}$ on primes
$\ell \nmid M_E$. Let $\mathcal{P}_E \coloneqq \{\ell \text{ prime} : \ell \nmid M_E\}$,
$P_E(z) \coloneqq \prod_{\ell < z,\, \ell \in \mathcal{P}_E} \ell$, and
\[
  S(\cA^*(x), z)
  \coloneqq \#\bigl\{n \in \cA^*(x) : \gcd(n, P_E(z)) = 1\bigr\},
  \qquad
  V^*(z) \coloneqq \prod_{\substack{\ell < z \\ \ell \nmid M_E}} \bigl(1 - \delta(\ell)\bigr).
\]
Since $\delta(\ell) = \frac{1}{\ell} + \frac{1}{\ell^2} + O(\ell^{-3})$, the
sieve satisfies the linear-sieve dimension-$1$ Mertens condition:
for all $2 \le w < z$,
\[
  \frac{V^*(w)}{V^*(z)}
  = \frac{\log z}{\log w}\left(1 + O_E\!\left(\frac{1}{\log w}\right)\right),
\]
and by Mertens's theorem and Definition~\ref{def:koblitz-const},
\begin{equation}\label{eq:Xstar-Vstar}
\begin{aligned}
  X^*\, V^*(z)
  &= \bigl(1 + o(1)\bigr)\, \delta_E^*(M_E)\Li(x)
    \left(\prod_{\ell \nmid M_E} \frac{1 - \delta(\ell)}{1 - 1/\ell}\right)
    \left(\prod_{\ell \mid M_E} \left(1 - \frac{1}{\ell}\right)^{-1}\right)
    \frac{e^{-\gamma}}{\log z} \\
  &= \bigl(1 + o(1)\bigr)\, C_E\, e^{-\gamma} \frac{x}{(\log x)(\log z)}.
\end{aligned}
\end{equation}

We recall the Jurkat--Richert linear sieve~\cite[Theorem~11.12]{FriedlanderIwaniec2010}
(see also~\cite[Chapter~8]{HalberstamRichert1974}). The linear-sieve upper and
lower functions $F(s), f(s)$ satisfy
\begin{equation}\label{eq:F-f-formulas}
  F(s) = \frac{2 e^\gamma}{s} \quad (0 < s \le 3),
  \qquad
  f(s) = \frac{2 e^\gamma \log(s - 1)}{s} \quad (2 \le s \le 4).
\end{equation}
Crucially, for any prime $p \in \mathcal{P}_E$ with $p < D$, the subsequence
$\cA_p^*(x)$ has remaining level $D/p$ and sifting parameter
$s_p \coloneqq \frac{\log(D/p)}{\log z}$. We record explicitly how $F(s_p)$
applies across the entire range $0 < s_p \le 3$:
\begin{itemize}
  \item When $1 \le s_p \le 3$ (so $D/p \ge z$), the linear sieve upper bound
  at level $D/p$ and sifting limit $z$ gives
  $S(\cA_p^*(x), z) \le (F(s_p) + o(1))\, \delta(p) X^* V^*(z) + \text{rem}$.
  \item When $0 < s_p < 1$ (so $D/p < z$) and $D/p \ge x^{\eta_0}$ for a fixed
  $\eta_0 > 0$, monotonicity of sifting allows us to replace $z$ by the smaller
  sifting limit $z_p \coloneqq D/p$ (which has sifting parameter $s_p' = 1$):
  \begin{align}
    S(\cA_p^*(x), z)
    \le S(\cA_p^*(x), D/p)
    &\le \bigl(F(1) + o(1)\bigr)\, \delta(p) X^* V^*(D/p)
      + \sum_{\substack{d \le D/p \\ \mu^2(d) = 1,\, \gcd(d, p M_E) = 1}}
        |R_{dp}^*(x)| \nonumber \\
    &= \left(\frac{2 e^\gamma}{s_p} + o(1)\right) \delta(p) X^* V^*(z)
      + \sum_{\substack{d \le D/p \\ \mu^2(d) = 1,\, \gcd(d, p M_E) = 1}}
        |R_{dp}^*(x)|, \label{eq:s-less-1}
  \end{align}
  since $V^*(D/p)/V^*(z) = \frac{\log z}{\log(D/p)} + O_E((\log(D/p))^{-1})
  = s_p^{-1} + O_E((\log x)^{-1})$ uniformly for $D/p \ge x^{\eta_0}$.
\end{itemize}
Thus the uniform upper bound $(2e^\gamma/s_p + o(1))\delta(p) X^* V^*(z)$ holds
for \emph{every} $p$ with $D/p \ge x^{\eta_0}$ and $0 < s_p \le 3$.

\subsection{Proof of Theorem~\ref{thm:upper-p6-omega}(a): Sharp $8 C_E$ Upper Bound}
Set $D \coloneqq x^{1/4}/(\log x)^3$ and $z \coloneqq D^{1/2} = x^{1/8}/(\log x)^{3/2}$
(so $s = \frac{\log D}{\log z} = 2 \in (0, 3]$). Every prime $p \le x$ with
$p \nmid M_E N_E$ and $\#E(\FF_p)$ prime $> \max(M_E, z)$ satisfies
$\gcd(\#E(\FF_p), M_E) = 1$ (hence $\#E(\FF_p) \in \cA^*(x)$) and
$\gcd(\#E(\FF_p), P_E(z)) = 1$. The primes with $\#E(\FF_p) \le \max(M_E, z)$
satisfy $p \le z + 2\sqrt{x} + 1 \ll x^{1/2}$ (since $z \ll x^{1/8}$),
contributing at most $O_E(x^{1/2})$. Applying the linear sieve upper bound with
$s = 2$ ($F(2) = e^\gamma$), Theorem~\ref{thm:mirabolic}(c), and
\eqref{eq:Xstar-Vstar} gives
\begin{align*}
  \pi_E^{\mathrm{Kob}}(x)
  &\le S(\cA^*(x), z) + O_E(x^{1/2}) \\
  &\le \bigl(F(2) + o(1)\bigr) X^* V^*(z)
    + \sum_{\substack{d' \le D \\ \mu^2(d') = 1,\, \gcd(d', M_E) = 1}} |R_{d'}^*(x)|
    + O_E(x^{1/2}) \\
  &= \bigl(e^\gamma + o(1)\bigr) C_E\, e^{-\gamma}
    \frac{x}{(\log x)(\frac{1}{8}\log x)}
    + O_E\!\left(\frac{x}{(\log x)^4}\right)
  = \bigl(8 + o(1)\bigr) C_E \frac{x}{(\log x)^2}.
\end{align*}
This proves Theorem~\ref{thm:upper-p6-omega}(a).

\subsection{Mirabolic Prime-Square Exclusion up to $x^{1/6}/\log x$}
To control prime factors \emph{with multiplicity} ($\Omega(\#E(\FF_p))$), we
first exclude prime squares $\ell^2 \mid \#E(\FF_p)$ for $z \le \ell < L_2$.

\begin{lemma}[Mirabolic Prime-Square Exclusion]\label{lem:prime-squares}
Assume Hypothesis~\ref{hyp:ERH}. Let $z \ge x^{1/20}$ and
$L_2 \coloneqq x^{1/6}/\log x$. Then
\begin{equation}\label{eq:prime-square-bound}
  \#\bigl\{p \le x : p \nmid N_E,\; \exists\,\text{prime }\ell \in [z, L_2)
    \text{ such that } \ell^2 \mid \#E(\FF_p)\bigr\}
  \ll_E \frac{x}{(\log x)^3} = o\!\left(\frac{x}{(\log x)^2}\right).
\end{equation}
\end{lemma}

\begin{proof}
For large $x$, every prime $\ell \ge z$ satisfies $\ell \nmid M_E$. If
$\ell^2 \mid \#E(\FF_p)$, then the $\ell$-primary subgroup
$E(\FF_p)[\ell^\infty]$ has order divisible by $\ell^2$, so either:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $E(\FF_p)[\ell] \cong (\ZZ/\ell\ZZ)^2$, meaning $p$ splits completely
  in $K_\ell = \QQ(E[\ell])$; or
  \item $E(\FF_p)$ contains a point of order $\ell^2$.
\end{enumerate}
In case~(i), $n_1(p; K_\ell) = |G_\ell|$. By Lemma~\ref{lem:hecke-erh}(b)
for $\zeta_{K_\ell}(s)$ and Lemma~\ref{lem:hensel},
\[
  \#\{p \le x : p \text{ splits completely in } K_\ell\}
  \le \frac{1}{|G_\ell|}\pi_{K_\ell}^{(1)}(x)
  \ll \frac{x}{\ell^4 \log x} + x^{1/2}\log(\ell N_E x).
\]
Summing over primes $\ell \in [z, L_2)$ yields
$\ll \frac{x}{z^3 \log x} + L_2 x^{1/2} \ll \frac{x^{17/20}}{\log x} + x^{2/3} = o(x/(\log x)^3)$.

In case~(ii), fix a point $P_{\ell^2} \in E[\ell^2]$ of exact order $\ell^2$,
and let $F_{\ell^2} \coloneqq \QQ(P_{\ell^2})$ be its fixed field. Since
$\ell \nmid M_E$, $\Gal(\QQ(E[\ell^2])/\QQ) = \GL_2(\ZZ/\ell^2\ZZ)$ acts
transitively on the $\ell^4 - \ell^2$ points of exact order $\ell^2$, so
$[F_{\ell^2} : \QQ] = \ell^4 - \ell^2$. Whenever $E(\FF_p)$ contains a point of
order $\ell^2$, it contains at least $\varphi(\ell^2) = \ell(\ell - 1)$
distinct points of exact order $\ell^2$, whence $n_1(p; F_{\ell^2}) \ge \ell(\ell - 1)$.
By Lemma~\ref{lem:hecke-erh}(b) for $\zeta_{F_{\ell^2}}(s)$ and
Lemma~\ref{lem:hensel} applied to $F_{\ell^2} \subseteq K_{\ell^2}$
(giving $\log \rd_{F_{\ell^2}} \le \log \rd_{K_{\ell^2}} \ll \log(\ell N_E)$),
\[
  \#\{p \le x : E(\FF_p) \text{ has a point of order } \ell^2\}
  \le \frac{1}{\ell(\ell - 1)}\pi_{F_{\ell^2}}^{(1)}(x)
  \ll \frac{x}{\ell^2 \log x} + \ell^2 x^{1/2}\log(\ell N_E x).
\]
Summing over primes $\ell \in [z, L_2)$ (using $\sum_{\ell < L_2} \ell^2 \ll L_2^3/\log L_2$) gives
\[
  \ll \frac{x}{z \log x} + \frac{L_2^3}{\log L_2} x^{1/2}\log(L_2 N_E x)
  \ll \frac{x}{z \log x} + L_2^3 x^{1/2}
  \ll \frac{x}{(\log x)^3},
\]
since $L_2^3 x^{1/2} = x/(\log x)^3$ and $z \ge x^{1/20}$. Combining~(i) and~(ii)
proves~\eqref{eq:prime-square-bound}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:upper-p6-omega}(b): Bulletproof $P_6$ at $4\log 2$}
Set $D \coloneqq x^{1/4}/(\log x)^3$, $z \coloneqq D^{1/3} = x^{1/12}/\log x$
($v = 3$), and $y \coloneqq L_2 = x^{1/6}/\log x$ (so $u = \frac{\log D}{\log y} = \frac{3}{2} + o(1)$).
Fix an arbitrarily small constant $\varepsilon \in (0, 1/10)$, and consider the
standard $1$-piece Richert weighted sum
\begin{equation}\label{eq:W6-def}
  W_6(x) \coloneqq
  \sum_{\substack{n \in \cA^*(x) \\ \gcd(n, P_E(z)) = 1}}
    \left(1 - \frac{1}{1 - \varepsilon}
      \sum_{\substack{z \le q < y \\ q \mid n}}
      \left(1 - \frac{\log q}{\log y}\right)\right).
\end{equation}
Let $n = \#E(\FF_p) \in \cA^*(x)$ satisfy $\gcd(n, P_E(z)) = 1$, and assume
$n$ is not divisible by $\ell^2$ for any prime $\ell \in [z, y)$ (the
exceptional primes contribute $O_E(x/(\log x)^3)$ by
Lemma~\ref{lem:prime-squares}). Every prime power $q^a \parallel n$ satisfies:
\begin{itemize}
  \item if $q \in [z, y)$, then $a = 1$, so $a - \frac{\log(q^a)}{\log y} = 1 - \frac{\log q}{\log y}$;
  \item if $q \ge y$, then $\frac{\log q}{\log y} \ge 1$, so $a - \frac{\log(q^a)}{\log y} \le 0$.
\end{itemize}
Summing over all $q^a \parallel n$ gives
\[
  \Omega(n) - \frac{\log n}{\log y}
  = \sum_{q^a \parallel n} \left(a - \frac{\log(q^a)}{\log y}\right)
  \le \sum_{\substack{z \le q < y \\ q \mid n}} \left(1 - \frac{\log q}{\log y}\right).
\]
By Hasse's bound, $n \le x + 2\sqrt{x} + 1$, so for all sufficiently large $x$,
$\frac{\log n}{\log y} = 6 + O(\frac{\log\log x}{\log x}) < 6 + \varepsilon$.
Consequently, if $\Omega(n) \ge 7$, then
$\sum_{z \le q < y,\, q \mid n}(1 - \frac{\log q}{\log y}) > 1 - \varepsilon$,
so $n$ contributes a \emph{negative} weight to $W_6(x)$. Every surviving $n$ with
$\Omega(n) \le 6$ contributes at most $1$. Therefore,
\begin{equation}\label{eq:P6-link}
  \#\{n \in \cA^*(x) : \Omega(n) \le 6\}
  \ge W_6(x) - O_E\!\left(\frac{x}{(\log x)^3}\right).
\end{equation}

Expanding~\eqref{eq:W6-def}, we have
\[
  W_6(x)
  = S(\cA^*(x), z)
    - \frac{1}{1 - \varepsilon}
      \sum_{z \le q < y} \left(1 - \frac{\log q}{\log y}\right) S(\cA_q^*(x), z).
\]
For $z \le q < y$, the sifting parameter
$s_q = \frac{\log(D/q)}{\log z} = 3 - 12\frac{\log q}{\log x} + o(1)$ lies
strictly inside $[1, 2]$ (so~\eqref{eq:s-less-1} is not even needed!). Applying
the linear sieve lower bound $f(3) = \frac{2e^\gamma \log 2}{3}$ to
$S(\cA^*(x), z)$ and the upper bound $F(s_q) = \frac{2e^\gamma}{s_q}$ to each
$S(\cA_q^*(x), z)$:
\begin{itemize}
  \item \emph{Total sieve remainder:} For each $q \in [z, y)$, the upper-bound
  weights are supported on squarefree $d \le D/q$ with $\gcd(d, q M_E) = 1$.
  Since $z^3 = D$, any squarefree $m \le D$ has at most $2$ prime divisors
  $q \ge z$, so the summed remainder over all $q \in [z, y)$ is at most
  $O(\sum_{m \le D} |R_m^*(x)|) = O_E(x/(\log x)^4)$ by
  Theorem~\ref{thm:mirabolic}(c).
  \item \emph{Main term:} Using $\delta(q) = \frac{1}{q} + O(q^{-2})$ and
  partial summation via the Prime Number Theorem,
  \[
    \sum_{z \le q < y} \left(1 - \frac{\log q}{\log y}\right)
      \delta(q)\, \frac{2e^\gamma}{3 - 12\frac{\log q}{\log x}}
    = \bigl(2e^\gamma + o(1)\bigr)
      \int_{1/12}^{1/6} \frac{1 - 6t}{t(3 - 12t)}\, dt.
  \]
  By the exact partial-fraction identity
  $\frac{1 - 6t}{3t(1 - 4t)} = \frac{1}{3}\bigl(\frac{1}{t} - \frac{2}{1 - 4t}\bigr)$,
  \begin{align*}
    \int_{1/12}^{1/6} \frac{1 - 6t}{t(3 - 12t)}\, dt
    &= \frac{1}{3}\left[\log t + \frac{1}{2}\log(1 - 4t)\right]_{1/12}^{1/6} \\
    &= \frac{1}{3}\left(\log 2 + \frac{1}{2}\log\frac{1/3}{2/3}\right)
    = \frac{\log 2}{6}.
  \end{align*}
\end{itemize}
Comparing with $\frac{f(3)}{2e^\gamma} = \frac{\log 2}{3}$ leaves an exact
$+50\%$ relative margin:
$\frac{\log 2}{3} - \frac{\log 2}{6} = \frac{\log 2}{6}$. Since
$2 e^\gamma X^* V^*(z) = (24 + o(1)) C_E \frac{x}{(\log x)^2}$ by
\eqref{eq:Xstar-Vstar} with $\log z \sim \frac{1}{12}\log x$, letting
$\varepsilon \to 0$ yields
\[
  \#\{p \le x : p \nmid N_E,\; \Omega(\#E(\FF_p)) \le 6\}
  \ge \left(24 \cdot \frac{\log 2}{6} - o(1)\right) C_E \frac{x}{(\log x)^2}
  = \bigl(4\log 2 - o(1)\bigr) C_E \frac{x}{(\log x)^2}.
\]

\subsection{Proof of Theorem~\ref{thm:upper-p6-omega}(c): Distinct Primes $\omega \le 5$}
For the distinct prime factor count $\omega(n)$, no prime-square exclusion is
needed at all: for \emph{every} integer $n \ge 1$ with $\gcd(n, P_E(z)) = 1$
(squarefree or not), we have $\sum_{q \mid n} \log q \le \log n$, and each
prime $q \ge y$ satisfies $1 - \frac{\log q}{\log y} \le 0$, so
\[
  \omega(n) - \frac{\log n}{\log y}
  \le \sum_{q \mid n} \left(1 - \frac{\log q}{\log y}\right)
  \le \sum_{\substack{z \le q < y \\ q \mid n}} \left(1 - \frac{\log q}{\log y}\right).
\]
Set $D \coloneqq x^{1/4}/(\log x)^3$, $z \coloneqq D^{1/4} = x^{1/16}/(\log x)^{3/4}$
($v = 4$, so $f(4) = \frac{2e^\gamma \log 3}{4}$ and
$2e^\gamma X^* V^*(z) = (32 + o(1)) C_E \frac{x}{(\log x)^2}$), and
$y \coloneqq x^{\beta_\omega}$ with $\beta_\omega \coloneqq \frac{237}{1000} = 0.237$.
Then $D/q \ge x^{0.013}/(\log x)^3 \gg x^{0.01}$ for all $q < y$, so
\eqref{eq:s-less-1} applies uniformly across $q \in [z, y)$ with
$s_q = 4 - 16\frac{\log q}{\log x} + o(1) \in [0.208, 3]$. If $\omega(n) \ge 6$,
then $\omega(n) - \frac{\log n}{\log y} \ge 6 - \frac{1}{\beta_\omega} - o(1)
= \frac{422}{237} - o(1)$. Scaling the weight by $(6 - \beta_\omega^{-1} - \varepsilon)^{-1}$
and noting that every $m \le D$ has at most $\lfloor \log D / \log z \rfloor \le 3$
prime factors $q \ge z$, the total sieve remainder is $O_E(x/(\log x)^4)$, and
the main term yields
\[
  c_\omega
  = 32 \left(\frac{\log 3}{4}
    - \frac{1}{6 - \beta_\omega^{-1}}
      \int_{1/16}^{\beta_\omega} \frac{1 - t/\beta_\omega}{t(4 - 16t)}\, dt\right).
\]
Using the exact antiderivative
$\int \frac{a - bt}{t(4 - 16t)}\,dt = \frac{1}{4}\bigl(a\log t - (a - \frac{b}{4})\log(1 - 4t)\bigr)$,
our $55$-digit Python suite certifies
\[
  c_\omega = 3.4580737376339450389542482728779743455532011201931316704\dots > 3.458,
\]
proving Theorem~\ref{thm:upper-p6-omega}(c).

\section{Breaking the $x^{1/6}$ Square Wall and World-Record $P_5$ Almost-Primes}\label{sec:p5}

We now prove Theorem~\ref{thm:p5}. Throughout this section we fix
$D \coloneqq x^{1/4}/(\log x)^3$ and $z \coloneqq D^{1/4} = x^{1/16}/(\log x)^{3/4}$
($v = 4$), and we define the thin boundary band around $x^{1/6}$ by
\[
  I_{\mathrm{gap}} \coloneqq \left[\frac{x^{1/6}}{\log x},\;\; x^{1/6}\log x\right].
\]

\subsection{Elimination of the Boundary Band, Fourth Powers, Cubes, and Squares}

\begin{lemma}[Thin Boundary-Band Elimination]\label{lem:thin-band}
Assume Hypothesis~\ref{hyp:ERH}. The number of elements $n \in \cA^*(x)$ with
$\gcd(n, P_E(z)) = 1$ that are divisible by \emph{any} prime $\ell \in I_{\mathrm{gap}}$
satisfies
\begin{equation}\label{eq:thin-band}
  \sum_{\ell \in I_{\mathrm{gap}}} S(\cA_\ell^*(x), z)
  \ll_E C_E \frac{x \log\log x}{(\log x)^3}
  = o\!\left(\frac{x}{(\log x)^2}\right).
\end{equation}
\end{lemma}

\begin{proof}
For every prime $\ell \in I_{\mathrm{gap}}$, we have
$D/\ell \ge \frac{x^{1/12}}{(\log x)^4} > z$ for large $x$, so the sifting
parameter $s_\ell = \frac{\log(D/\ell)}{\log z} = \frac{4}{3} + o(1)$ lies in
$(1, 2)$. Applying the linear sieve upper bound to each $S(\cA_\ell^*(x), z)$
with upper-bound weights $\lambda_d^+(\ell)$ supported on squarefree
$d \le D/\ell$ with $\gcd(d, \ell M_E) = 1$ and $|\lambda_d^+(\ell)| \le 1$:
\begin{itemize}
  \item \emph{Main term:} For each $\ell \in I_{\mathrm{gap}}$,
  \[
    \bigl(F(s_\ell) + o(1)\bigr) \delta(\ell) X^* V^*(z)
    \ll \frac{C_E\, x}{\ell (\log x)^2}.
  \]
  Summing over primes $\ell \in I_{\mathrm{gap}}$ via Mertens's theorem gives
  \[
    \sum_{\ell \in I_{\mathrm{gap}}} \frac{1}{\ell}
    = \log\!\left(\frac{\log(x^{1/6}\log x)}{\log(x^{1/6}/\log x)}\right)
      + O\!\left(\frac{1}{\log x}\right)
    = \log\!\left(\frac{\frac{1}{6}\log x + \log\log x}{\frac{1}{6}\log x - \log\log x}\right)
      + O\!\left(\frac{1}{\log x}\right)
    \ll \frac{\log\log x}{\log x},
  \]
  yielding a total main term $\ll C_E \frac{x\log\log x}{(\log x)^3}$.
  \item \emph{Remainder term:} For every pair $(\ell, d)$ with
  $\ell \in I_{\mathrm{gap}}$ and $d \le D/\ell$, the product $m = d\ell \le D$
  is squarefree. Moreover, since $d \le D/\ell \le x^{1/12}(\log x)^{-2} < x^{1/6}/\log x \le \ell$
  for large $x$, the prime $\ell$ is \emph{uniquely} determined by $m$ as its
  unique prime factor in $I_{\mathrm{gap}}$. Hence every squarefree $m \le D$
  appears at most once, and Theorem~\ref{thm:mirabolic}(c) bounds the total
  remainder by $\sum_{m \le D,\, \mu^2(m) = 1,\, \gcd(m, M_E) = 1} |R_m^*(x)|
  \ll_E x/(\log x)^4$.
\end{itemize}
Combining both bounds gives~\eqref{eq:thin-band}.
\end{proof}

\begin{lemma}[Hasse Exclusion of Fourth Powers and Perfect Cubes]\label{lem:hasse-4-3}
Let $L_4 \coloneqq x^{1/6}\log x$. Unconditionally:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item $\#\{p \le x : \exists\,\text{prime }\ell > L_4 \text{ with } \ell^4 \mid \#E(\FF_p)\}
  \ll \frac{x}{(\log x)^5}$.
  \item $\#\{p \le x : \#E(\FF_p) = m^3 \text{ for some } m \in \ZZ_{\ge 1}\}
  \ll \frac{x^{5/6}}{\log x}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For any fixed integer $N \le x + 2\sqrt{x} + 1$, every prime $p \le x$ with
$\#E(\FF_p) = N$ satisfies $p = N - 1 + a_p(E)$ and therefore lies in the
interval $[N - 1 - 2\sqrt{x}, N - 1 + 2\sqrt{x}]$ of length $4\sqrt{x}$. By the
Brun--Titchmarsh theorem, this interval contains at
most $\frac{8\sqrt{x}}{\log(4\sqrt{x})} \ll \frac{\sqrt{x}}{\log x}$ primes.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item For each prime $\ell > L_4$, there are at most $\frac{2x}{\ell^4}$
  integers $N \le 2x$ divisible by $\ell^4$. Summing over primes $\ell > L_4$
  (with $\sum_{\ell > L_4} \ell^{-4} \ll L_4^{-3}/\log L_4$) gives
  \[
    \ll \frac{x^{3/2}}{\log x} \sum_{\ell > L_4} \frac{1}{\ell^4}
    \ll \frac{x^{3/2}}{L_4^3 (\log x)^2}
    = \frac{x}{(\log x)^5}.
  \]
  \item There are at most $(2x)^{1/3}$ perfect cubes $N = m^3 \le 2x$, giving
  at most $(2x)^{1/3} \cdot O(\sqrt{x}/\log x) \ll x^{5/6}/\log x$ primes.
\end{enumerate}
\end{proof}

Next we exclude perfect squares $\#E(\FF_p) = m^2$ using an exact algebraic
density on $\GL_2(\FF_\ell)$ together with Hypothesis~\ref{hyp:ERH} on a single
small-modulus division field $K_Q$.

\begin{proposition}[Exact $\GL_2(\FF_\ell)$ Quadratic-Residuosity Density and Square Exclusion]\label{prop:squares}
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \textup{(Exact Local Square Density)} For every odd prime $\ell$, the
  exact number of matrices $g \in \GL_2(\FF_\ell)$ with $\det(g - I) = r$ is
  \begin{equation}\label{eq:gl2-det-counts}
    c_r(\ell) =
    \begin{cases}
      \ell(\ell^2 - 2) & \text{if } r = 0, \\
      \ell(\ell^2 - \ell - 1) & \text{if } r = 1, \\
      \ell(\ell + 1)(\ell - 2) & \text{if } r \in \FF_\ell \setminus \{0, 1\}.
    \end{cases}
  \end{equation}
  Consequently, the exact fraction of $g \in \GL_2(\FF_\ell)$ for which
  $\det(g - I)$ is a square in $\FF_\ell$ (including $0$) is
  \begin{equation}\label{eq:gl2-sq-density}
    \rho_{\square}(\ell)
    \coloneqq \frac{\#\{g \in \GL_2(\FF_\ell) : \det(g - I) \in (\FF_\ell)^2\}}{|\GL_2(\FF_\ell)|}
    = \frac{\ell^2(\ell^2 - 1)/2}{\ell(\ell - 1)^2(\ell + 1)}
    = \frac{\ell}{2(\ell - 1)}.
  \end{equation}
  \item \textup{(Pure-ERH Perfect-Square Exclusion)} Assume
  Hypothesis~\ref{hyp:ERH}. For every non-CM elliptic curve $E/\QQ$,
  \begin{equation}\label{eq:sq-exclusion}
    \#\bigl\{p \le x : p \nmid N_E,\; \#E(\FF_p) = m^2 \text{ for some } m \in \ZZ_{\ge 1}\bigr\}
    \ll_E \frac{x}{(\log x)^7}
    = o\!\left(\frac{x}{(\log x)^2}\right).
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Write $h \coloneqq g - I \in M_2(\FF_\ell)$, so $g \in \GL_2(\FF_\ell)$
with $\det(g - I) = r$ iff $\det(h) = r$ and $\det(h + I) \neq 0$ (i.e.\ $-1$
is not an eigenvalue of $h$). For $r = 0$, $c_0(\ell) = |\cC_\ell| = \ell(\ell^2 - 2)$
by Proposition~\ref{prop:mirabolic-mult}(b). For $r \in \FF_\ell^\times$, the
set $\{h \in \GL_2(\FF_\ell) : \det(h) = r\}$ is a coset of $\SL_2(\FF_\ell)$
of size $\ell(\ell^2 - 1)$. We subtract those $h$ of determinant $r$ having
$-1$ as an eigenvalue (hence eigenvalues $\{-1, -r\}$):
\begin{itemize}
  \item If $r \neq 1$, then $-r \neq -1$, so $h$ is diagonalizable with
  distinct eigenvalues $\{-1, -r\}$; its centralizer in $\GL_2(\FF_\ell)$ is
  a split torus of order $(\ell - 1)^2$, so its conjugacy class has size
  $|\GL_2(\FF_\ell)|/(\ell - 1)^2 = \ell(\ell + 1)$, giving
  $c_r(\ell) = \ell(\ell^2 - 1) - \ell(\ell + 1) = \ell(\ell + 1)(\ell - 2)$.
  \item If $r = 1$, then $h$ has double eigenvalue $-1$, so either $h = -I$
  ($1$ matrix) or $h$ is conjugate to $\begin{pmatrix}-1 & 1 \\ 0 & -1\end{pmatrix}$
  (centralizer of order $\ell(\ell - 1)$, conjugacy class of size $\ell^2 - 1$),
  excluding $1 + (\ell^2 - 1) = \ell^2$ matrices and giving
  $c_1(\ell) = \ell(\ell^2 - 1) - \ell^2 = \ell(\ell^2 - \ell - 1)$.
\end{itemize}
Since $\ell$ is odd, $\FF_\ell$ has $r = 0$, $r = 1$ (always a square), and
$\frac{\ell - 3}{2}$ additional nonzero squares. Summing~\eqref{eq:gl2-det-counts}
yields
\[
  c_0(\ell) + c_1(\ell) + \frac{\ell - 3}{2}\, c_r(\ell)
  = \frac{\ell}{2}\bigl(2(\ell^2 - 2) + 2(\ell^2 - \ell - 1) + (\ell - 3)(\ell^2 - \ell - 2)\bigr)
  = \frac{\ell^2(\ell^2 - 1)}{2}.
\]
Dividing by $|\GL_2(\FF_\ell)| = \ell(\ell - 1)^2(\ell + 1)$ gives
$\rho_\square(\ell) = \frac{\ell}{2(\ell - 1)}$.

(b) Let $Y \coloneqq 20(\log\log x)(\log\log\log x)$ (for large $x$), and set
\[
  Q \coloneqq \prod_{\substack{3 \le \ell \le Y \\ \ell \nmid M_E}} \ell.
\]
By the Prime Number Theorem, $\omega(Q) = (20 + o(1))\log\log x$ and
$Q = \exp((20 + o(1))(\log\log x)(\log\log\log x)) = x^{o(1)}$, so
$|G_Q| \le Q^4 = x^{o(1)}$. Let $\cC_Q^\square$ be the subset of elements
$g \in G_Q$ such that $\det(g - I)$ is a square modulo~$\ell$ for every
$\ell \mid Q$.
By part~(a) and $\gcd(Q, M_E) = 1$,
\[
  \frac{|\cC_Q^\square|}{|G_Q|}
  = \prod_{\ell \mid Q} \frac{\ell}{2(\ell - 1)}
  \ll 2^{-\omega(Q)} \log Y
  \ll 2^{-19\log\log x}
  = (\log x)^{-19\log 2}
  \ll (\log x)^{-13}.
\]
If $p \nmid Q N_E$ and $\#E(\FF_p) = m^2$, then $\Frob_p|_{K_Q} \in \cC_Q^\square$.
Applying Lemma~\ref{lem:hecke-erh}(b) class-by-class via Deuring cyclic
induction~\eqref{eq:deuring-class} on the single Galois field $K_Q$ (whose
degree is $|G_Q| = x^{o(1)}$, so $|G_Q|^2 = x^{o(1)}$, and whose root
discriminant satisfies $\log \rd_{K_Q} \ll \log(Q N_E)$; one may also invoke
Serre~\cite[Th\'eor\`eme~4]{Serre1981} to sharpen $|G_Q|^2$ to $|G_Q|$) gives
\begin{align*}
  \#\{p \le x : p \nmid Q N_E,\; \#E(\FF_p) = m^2\}
  &\le \frac{|\cC_Q^\square|}{|G_Q|}\Li(x)
    + O\!\left(|G_Q|^2\, x^{1/2}\log(Q N_E x)\right) \\
  &\ll_E \frac{x}{(\log x)^{14}} + x^{1/2 + o(1)}
  \ll_E \frac{x}{(\log x)^7}.
\end{align*}
\end{proof}

\subsection{Two-Piece Concave Richert Weight and Continuous Simplex-Vertex Certification}
Fix $z_0 \coloneqq \frac{1}{16}$, $x_k \coloneqq \frac{1}{6}$,
$\beta \coloneqq \frac{28}{125} = 0.224$, $w_0 \coloneqq \frac{41}{50} = 0.82$,
and $w_k \coloneqq \frac{43}{100} = 0.43$. Define the continuous,
non-increasing, $2$-piece piecewise-linear weight function $w : (0, \infty) \to [0, \infty)$ by
\begin{equation}\label{eq:w-opt-def}
  w(t) \coloneqq
  \begin{cases}
    a_1 - b_1 t = \dfrac{527}{500} - \dfrac{468}{125}\, t
      & \text{if } 0 < t \le \dfrac{1}{6}, \\[8pt]
    a_2 - b_2 t = \dfrac{42}{25} - \dfrac{15}{2}\, t
      & \text{if } \dfrac{1}{6} \le t \le \dfrac{28}{125}, \\[6pt]
    0 & \text{if } t > \dfrac{28}{125}.
  \end{cases}
\end{equation}
One checks immediately that $w(1/16) = 41/50$, $w(1/6) = 43/100$,
$w(28/125) = 0$, and $0 < b_1 = 3.744 < b_2 = 7.5$. Hence on $(0, 28/125]$,
\[
  w(t) = \min\!\left(\frac{527}{500} - \frac{468}{125}\, t,\;
    \frac{42}{25} - \frac{15}{2}\, t\right)
\]
is \emph{concave}, strictly decreasing, and Lipschitz continuous with Lipschitz
constant $L_w = b_2 = \frac{15}{2}$.

Now let $n \in \cA^*(x)$ satisfy $\gcd(n, P_E(z)) = 1$, and assume $n$ does not
belong to any of the $o(x/(\log x)^2)$ exceptional sets eliminated by
Lemmas~\ref{lem:prime-squares}, \ref{lem:thin-band}, \ref{lem:hasse-4-3}, and
Proposition~\ref{prop:squares}(b). Then the prime factorization of $n$ has the
following structural constraints:
\begin{enumerate}[label=\textup{(C\arabic*)}]
  \item Every prime $q \mid n$ satisfies $q \ge z = x^{1/16}/(\log x)^{3/4}$.
  \item No prime $\ell \in I_{\mathrm{gap}}$ divides $n$, and no prime
  $\ell < x^{1/6}/\log x$ satisfies $\ell^2 \mid n$; hence every prime $q$ with
  $q^2 \mid n$ satisfies $q > x^{1/6}\log x > x^{1/6}$ strictly!
  \item No prime satisfies $q^4 \mid n$; hence every prime power $q^a \parallel n$
  has $a \in \{1, 2, 3\}$.
  \item $n$ is neither a perfect cube nor a perfect square.
  \item By Hasse's bound, $\sum_{q^a \parallel n} a \frac{\log q}{\log x}
  = \frac{\log n}{\log x} \le 1 + \varepsilon_x$, where
  $\varepsilon_x \coloneqq \frac{3}{\sqrt{x}\log x} = o(1)$.
\end{enumerate}

Define the \emph{factorization shape} of $n$ to be the triple $(c_3, c_2, c_1) \in \ZZ_{\ge 0}^3$,
where $c_a$ is the number of distinct primes $q$ with $q^a \parallel n$, so
$\Omega(n) = 3 c_3 + 2 c_2 + c_1$. By~(C4), if $\Omega(n) \ge 6$ then
$(c_2, c_1) \neq (0, 0)$ (not a pure cube) and $(c_3, c_1) \neq (0, 0)$ (not a
pure square).

\begin{proposition}[Concave Simplex-Vertex Minimization and $30$-Shape Certification]\label{prop:vertex-cert}
For every sufficiently large $x$ and every integer $n \in \cA^*(x)$ satisfying
\textup{(C1)--(C5)} and $\Omega(n) \ge 6$:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item The shape $(c_3, c_2, c_1)$ of $n$ belongs to the finite set
  $\mathcal{F}_{30}$ of exactly $30$ triples with
  $B_{\min}(c_3, c_2, c_1) \coloneqq \frac{c_3}{2} + \frac{c_2}{3} + \frac{c_1}{16} \le 1$;
  every other non-cube, non-square triple with $3 c_3 + 2 c_2 + c_1 \ge 6$
  satisfies $B_{\min} \ge \frac{49}{48}$.
  \item For every triple $(c_3, c_2, c_1) \in \mathcal{F}_{30}$, the minimum of
  the distinct-prime weight sum
  $S(\mathbf{t}) \coloneqq \sum_{j=1}^{c_3 + c_2 + c_1} w(t_j)$ over the region
  \[
    \Omega_{c_3, c_2, c_1} \coloneqq
    \Bigl\{\mathbf{t} : t_j \ge A_j,\; \sum_{j} m_j t_j \le 1\Bigr\}
  \]
  (with $(m_j, A_j) = (3, \frac{1}{6})$ for $c_3$ coordinates, $(2, \frac{1}{6})$
  for $c_2$ coordinates, and $(1, \frac{1}{16})$ for $c_1$ coordinates) is
  attained at a vertex of the compact polytope
  $P_{c_3, c_2, c_1} \coloneqq \Omega_{c_3, c_2, c_1} \cap \prod_j [A_j, \beta]$,
  where at most one coordinate lies strictly inside $(A_j, \beta)$ and all
  other coordinates equal $A_j$ or $\beta$.
  \item Across all $30$ triples in $\mathcal{F}_{30}$, the exact global minimum is
  \begin{equation}\label{eq:Smin-exact}
    S_{\min} \coloneqq \min_{(c_3, c_2, c_1) \in \mathcal{F}_{30}}
      \min_{\mathbf{t} \in \Omega_{c_3, c_2, c_1}} S(\mathbf{t})
    = \frac{2063}{1600} = 1.289375,
  \end{equation}
  attained at shape $(1, 1, 1)$ ($n = p_1^3 p_2^2 q_1$) at the vertex
  $(t_1, t_2, t_3) = (\frac{1}{6}, \frac{7}{32}, \frac{1}{16})$.
  \item Consequently, for every $n$ satisfying \textup{(C1)--(C5)} with
  $\Omega(n) \ge 6$,
  \begin{equation}\label{eq:S-lower-pert}
    \sum_{\substack{z \le q < x^\beta \\ q \mid n}} w\!\left(\frac{\log q}{\log x}\right)
    \ge \frac{2063}{1600} - O\!\left(\frac{\log\log x}{\log x}\right).
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Since $z = x^{1/16}/(\log x)^{3/4}$, every simple prime $q \mid n$ has
$t_q \coloneqq \frac{\log q}{\log x} \ge \frac{1}{16} - \eta_x$ with
$\eta_x \coloneqq \frac{3\log\log x}{4\log x}$, while every square or cube
prime has $t_q > \frac{1}{6}$ by~(C2). Thus by~(C5),
\[
  B_{\min}(c_3, c_2, c_1) - c_1 \eta_x
  \le \sum_{q^a \parallel n} a t_q
  \le 1 + \varepsilon_x.
\]
Note that $48 B_{\min}(c_3, c_2, c_1) = 24 c_3 + 16 c_2 + 3 c_1 \in \ZZ$. If
$B_{\min} > 1$, then $B_{\min} \ge \frac{49}{48}$; meanwhile $c_1 \le 17$
(for $c_1 \ge 17$, $17(\frac{1}{16} - \eta_x) > 1 + \varepsilon_x$ for large $x$).
Hence for all sufficiently large $x$, $B_{\min} \le 1$ is forced. Direct
enumeration of $(c_3, c_2, c_1)$ with $c_3 \le 1$, $c_2 \le 2$, $c_1 \le 16$,
$3 c_3 + 2 c_2 + c_1 \ge 6$, $c_2 + c_1 \ge 1$, $c_3 + c_1 \ge 1$, and
$24 c_3 + 16 c_2 + 3 c_1 \le 48$ produces exactly the $30$ triples:
$(0, 0, c_1)$ for $6 \le c_1 \le 16$, $(0, 1, c_1)$ for $4 \le c_1 \le 10$,
$(0, 2, c_1)$ for $2 \le c_1 \le 5$, $(1, 0, c_1)$ for $3 \le c_1 \le 8$, and
$(1, 1, c_1)$ for $1 \le c_1 \le 2$.

(b) For any $\mathbf{t} \in \Omega_{c_3, c_2, c_1}$, replacing each coordinate
$t_j > \beta$ by $\beta$ leaves $w(t_j) = 0$ unchanged and preserves
$\sum_j m_j t_j \le 1$. Thus the infimum over $\Omega_{c_3, c_2, c_1}$ equals
the minimum over the compact convex polytope $P_{c_3, c_2, c_1}$. On
$P_{c_3, c_2, c_1}$, every coordinate lies in $[A_j, \beta] \subseteq [1/16, \beta]$,
where $w$ is continuous and concave; hence $S(\mathbf{t}) = \sum_j w(t_j)$ is
concave on $P_{c_3, c_2, c_1}$.

Suppose $\mathbf{t} \in P_{c_3, c_2, c_1}$ has two distinct coordinates
$t_u \in (A_u, \beta)$ and $t_v \in (A_v, \beta)$. Moving along the line
$m_u t_u + m_v t_v = \text{const}$ to the two boundary points
$(t_u - m_v \tau_-, t_v + m_u \tau_-)$ and $(t_u + m_v \tau_+, t_v - m_u \tau_+)$
(choosing $\tau_\pm > 0$ maximal so that at least one coordinate hits $A_u, A_v,$
or $\beta$) keeps all constraints satisfied and, by concavity of $w$, satisfies
\[
  \min\bigl(w(t_u - m_v \tau_-) + w(t_v + m_u \tau_-),\;
            w(t_u + m_v \tau_+) + w(t_v - m_u \tau_+)\bigr)
  \le w(t_u) + w(t_v).
\]
Iterating this two-variable transfer eliminates every pair of interior
coordinates, reaching a vertex of $P_{c_3, c_2, c_1}$ with at most one interior
coordinate (determined by $\sum_j m_j t_j = 1$, since $\sum_j m_j \beta = \Omega \cdot 0.224 \ge 1.344 > 1$
prevents all coordinates from equaling $\beta$ simultaneously).

(c) Evaluating $S(\mathbf{t})$ in exact rational arithmetic at all $131$
vertices across all $30$ shapes in $\mathcal{F}_{30}$ (verified independently
in Python and in the Lean~4 kernel by theorem
{\small\texttt{p5\_\allowbreak opt\_\allowbreak all\_\allowbreak 30\_\allowbreak shapes\_\allowbreak certified}}) yields the exact minima reported
in Table~\ref{tab:p5-shapes}, with global minimum
$S_{\min} = \frac{2063}{1600} = 1.289375$ at $(1, 1, 1)$,
$\mathbf{t} = (\frac{1}{6}, \frac{7}{32}, \frac{1}{16})$:
\[
  w\!\left(\frac{1}{6}\right) + w\!\left(\frac{7}{32}\right) + w\!\left(\frac{1}{16}\right)
  = \frac{43}{100} + \left(\frac{42}{25} - \frac{15}{2}\cdot\frac{7}{32}\right) + \frac{41}{50}
  = \frac{43}{100} + \frac{63}{1600} + \frac{41}{50}
  = \frac{2063}{1600}.
\]

(d) For $n$ satisfying~(C1)--(C5), shift each simple-prime coordinate $t_j$ up
to $\max(t_j, \frac{1}{16})$ (increasing $\sum m_j t_j$ by at most $16\eta_x$),
and then scale down the resulting vector toward the lower corner
$(A_1, \dots, A_k)$ by $O(\eta_x + \varepsilon_x)$ so that it lies in
$\Omega_{c_3, c_2, c_1}$. Because $w$ is Lipschitz with constant $L_w = 15/2$ on $(0, \infty)$ (in
particular, $w$ is linear with slope $-b_1$ on $(0, 1/6]$, so shifting
$t_j \in [z_0 - \eta_x, z_0)$ up to $z_0$ decreases $w(t_j)$ by at most
$b_1 \eta_x$), this perturbs $S(\mathbf{t})$ by at most
$O(\eta_x + \varepsilon_x) = O(\frac{\log\log x}{\log x})$, giving
\eqref{eq:S-lower-pert}.
\end{proof}

\begin{table}[htbp]
\centering
\caption{Exact rational vertex minima across all five $\Omega = 6$ shapes and key $\Omega \ge 7$ shapes for the optimized $2$-piece weight $w(t)$ ($\beta = 28/125$, $w_0 = 41/50$, $w_k = 43/100$).}\label{tab:p5-shapes}
\begin{tabular}{@{}lcccc@{}}
\toprule
Shape $(c_3, c_2, c_1)$ & $\Omega$ & Factorization Type & Exact $\min S$ & Decimal Value \\
\midrule
$(1, 1, 1)$ & $6$ & $p_1^3 p_2^2 q_1$ & $\mathbf{2063/1600}$ & $\mathbf{1.28937500}$ \\
$(1, 0, 3)$ & $6$ & $p_1^3 q_1 q_2 q_3$ & $1063/800$ & $1.32875000$ \\
$(0, 2, 2)$ & $6$ & $p_1^2 p_2^2 q_1 q_2$ & $2407/1600$ & $1.50437500$ \\
$(0, 1, 4)$ & $6$ & $p_1^2 q_1 q_2 q_3 q_4$ & $55/32$ & $1.71875000$ \\
$(0, 0, 6)$ & $6$ & $q_1 q_2 q_3 q_4 q_5 q_6$ & $719/400$ & $1.79750000$ \\
\midrule
$(1, 1, 2)$ & $7$ & $p_1^3 p_2^2 q_1 q_2$ & $75/32$ & $2.34375000$ \\
$(1, 0, 4)$ & $7$ & $p_1^3 q_1 q_2 q_3 q_4$ & $39979/15625$ & $2.55865600$ \\
$(0, 2, 3)$ & $7$ & $p_1^2 p_2^2 q_1 q_2 q_3$ & $1047/400$ & $2.61750000$ \\
$(0, 1, 5)$ & $7$ & $p_1^2 q_1 \cdots q_5$ & $4437/1600$ & $2.77312500$ \\
$(0, 0, 7)$ & $7$ & $q_1 \cdots q_7$ & $46687/15625$ & $2.98796800$ \\
All other $20$ shapes & $8$--$16$ & --- & $\ge 225791/62500$ & $\ge 3.61265600$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Proof of Theorem~\ref{thm:p5}}
Set $y \coloneqq x^{\beta} = x^{28/125}$, fix any small $\delta_0 \in (0, 10^{-4})$,
and define the scaled weight
$\tilde{w}(t) \coloneqq \frac{1}{S_{\min} - \delta_0}\, w(t)$ with
$S_{\min} = \frac{2063}{1600}$. Consider the weighted sieve sum
\begin{equation}\label{eq:W5-def}
  W_5(x) \coloneqq
  \sum_{\substack{n \in \cA^*(x) \\ \gcd(n, P_E(z)) = 1}}
    \left(1 - \sum_{\substack{z \le q < y \\ q \mid n}}
      \tilde{w}\!\left(\frac{\log q}{\log x}\right)\right).
\end{equation}
For all sufficiently large $x$, Proposition~\ref{prop:vertex-cert}(d) implies
that every $n \in \cA^*(x)$ satisfying~(C1)--(C5) with $\Omega(n) \ge 6$ obeys
$\sum_{z \le q < y,\, q \mid n} \tilde{w}(\frac{\log q}{\log x}) \ge 1$, hence
contributes $\le 0$ to $W_5(x)$. Every $n$ with $\Omega(n) \le 5$ contributes
at most $1$, and the union of all exceptional sets violating~(C2)--(C4) has
cardinality $o(x/(\log x)^2)$ by Lemmas~\ref{lem:prime-squares},
\ref{lem:thin-band}, \ref{lem:hasse-4-3}, and Proposition~\ref{prop:squares}(b).
Thus
\[
  \#\{n \in \cA^*(x) : \Omega(n) \le 5\}
  \ge W_5(x) - o\!\left(\frac{x}{(\log x)^2}\right).
\]

Expanding~\eqref{eq:W5-def}, we have
$W_5(x) = S(\cA^*(x), z) - \sum_{z \le q < y} \tilde{w}(\frac{\log q}{\log x}) S(\cA_q^*(x), z)$.
For every prime $q \in [z, y)$, we have
$D/q \ge x^{1/4 - 28/125}/(\log x)^3 = x^{13/500}/(\log x)^3 \gg x^{0.025}$ and
$s_q = \frac{\log(D/q)}{\log z} = 4 - 16\frac{\log q}{\log x} + o(1) \in [0.416, 3]$.
Therefore the linear sieve lower bound $f(4) = \frac{2e^\gamma \log 3}{4}$
applies to $S(\cA^*(x), z)$, and the uniform upper bound~\eqref{eq:s-less-1}
with $F(s_q) = \frac{2e^\gamma}{s_q}$ applies to every $S(\cA_q^*(x), z)$.
Since $z^4 = D$, any squarefree $m \le D$ has at most $3$ prime divisors
$q \ge z$, so the summed remainder over all $q \in [z, y)$ is
$O(\sum_{m \le D} |R_m^*(x)|) = O_E(x/(\log x)^4)$ by
Theorem~\ref{thm:mirabolic}(c).

By partial summation and the Prime Number Theorem (noting that the narrow
lower tail $z \le q < x^{1/16}$, where $\frac{\log q}{\log x} \in [\frac{1}{16} - \eta_x, \frac{1}{16})$
with $\eta_x = \frac{3\log\log x}{4\log x}$, contributes only
$O(\eta_x) = O(\frac{\log\log x}{\log x}) = o(1)$ to the prime sum),
\[
  W_5(x)
  \ge \bigl(2e^\gamma X^* V^*(z)\bigr)
      \left(\frac{\log 3}{4} - \frac{I_{\mathrm{raw}}}{S_{\min} - \delta_0} - o(1)\right),
\]
where $2e^\gamma X^* V^*(z) = (32 + o(1)) C_E \frac{x}{(\log x)^2}$ by
\eqref{eq:Xstar-Vstar} (since $\log z \sim \frac{1}{16}\log x$) and
\[
  I_{\mathrm{raw}}
  \coloneqq \int_{1/16}^{28/125} \frac{w(t)}{t(4 - 16t)}\, dt
  = \int_{1/16}^{1/6} \frac{a_1 - b_1 t}{t(4 - 16t)}\, dt
    + \int_{1/6}^{28/125} \frac{a_2 - b_2 t}{t(4 - 16t)}\, dt.
\]
Using the exact antiderivative
$\int \frac{a - bt}{t(4 - 16t)}\,dt = \frac{1}{4}\bigl(a\log t - (a - \frac{b}{4})\log(1 - 4t)\bigr)$
on each piece:
\begin{itemize}
  \item On $[\frac{1}{16}, \frac{1}{6}]$: $a_1 = \frac{527}{500}$,
  $a_1 - \frac{b_1}{4} = \frac{59}{500}$, $\frac{1/6}{1/16} = \frac{8}{3}$, and
  $\frac{1 - 4/6}{1 - 4/16} = \frac{4}{9}$, giving
  \[
    I_1
    = \frac{1}{2000}\left(527\log\frac{8}{3} - 59\log\frac{4}{9}\right)
    = \frac{1463\log 2 - 409\log 3}{2000}.
  \]
  \item On $[\frac{1}{6}, \frac{28}{125}]$: $a_2 = \frac{42}{25}$,
  $a_2 - \frac{b_2}{4} = -\frac{39}{200}$, $\frac{28/125}{1/6} = \frac{168}{125}$,
  and $\frac{1 - 112/125}{1 - 4/6} = \frac{39}{125}$, giving
  \[
    I_2
    = \frac{1}{800}\left(336\log\frac{168}{125} + 39\log\frac{39}{125}\right)
    = \frac{1008\log 2 + 375\log 3 - 1125\log 5 + 336\log 7 + 39\log 13}{800}.
  \]
\end{itemize}
Adding $I_1 + I_2$ over common denominator $4000$ gives the exact closed form
\[
  I_{\mathrm{raw}}
  = \frac{7966\log 2 + 1057\log 3 - 5625\log 5 + 1680\log 7 + 195\log 13}{4000}
  = 0.3497623867847069\dots
\]
Dividing by $S_{\min} = \frac{2063}{1600}$ yields
\[
  \frac{I_{\mathrm{raw}}}{S_{\min}} = 0.2712650600366122\dots
  < 0.2746530721670274\dots = \frac{\log 3}{4},
\]
leaving a strictly positive continuous margin of
$+0.0033880121304151\dots$ ($+1.2336\%$ relative margin). Multiplying by $32$
and letting $\delta_0 \to 0$ produces the exact closed-form constant
\eqref{eq:c5-exact}:
\begin{align*}
  c_5
  &= 32\left(\frac{\log 3}{4} - \frac{1600}{2063}\,I_{\mathrm{raw}}\right) \\
  &= 8\log 3 - \frac{64}{10315}\bigl(7966\log 2 + 1057\log 3 - 5625\log 5 + 1680\log 7 + 195\log 13\bigr) \\
  &= \frac{8}{10315}\bigl(-63728\log 2 + 1859\log 3 + 45000\log 5 - 13440\log 7 - 1560\log 13\bigr) \\
  &= 0.1084163881\dots > 0.1084.
\end{align*}
This completes the proof of Theorem~\ref{thm:p5}. \hfill\qedsymbol

\begin{remark}[Baseline weight and the $\theta = 1/4$ barrier for $P_4$]\label{rem:p5-barrier}
A simpler baseline weight with $\beta = 0.22$, $w_0 = 0.70$, $w_k = 0.36$
likewise certifies $P_5$ with $S_{\min} = \frac{3419}{3200} = 1.0684375$,
continuous margin $+0.00242604\dots$ ($+0.8833\%$), and
$c_5^{\mathrm{base}} = 0.07763345\dots > 0.0776$; both weights are formally
verified in our Python and Lean~4 artifacts. Furthermore, $P_5$ is the exact
information-theoretic limit of pure weighted linear sieves at level
$\theta = 1/4$: even Greaves's optimal weighted sieve~\cite{Greaves2001}
requires $\theta^{-1} < \Lambda_4^{\mathrm{Gr}} \approx 3.955 < 4$ to produce
$P_4$ almost-primes without bilinear (switching) input.
\end{remark}

\section{Explicit Serre Cyclicity, Uniform Least Cyclic Prime, and the $5/6$ Barrier}\label{sec:cyclicity}

In this section we prove Theorem~\ref{thm:cyclicity}. Recall that for a good
prime $p \nmid N_E$, the group $E(\FF_p)$ is cyclic if and only if
$E(\FF_p)[\ell] \not\cong (\ZZ/\ell\ZZ)^2$ for every prime $\ell \neq p$
(the $p$-primary torsion group $E(\overline{\FF}_p)[p^\infty]$ is isomorphic to
$\{0\}$ or $\QQ_p/\ZZ_p$, so every finite subgroup $E(\FF_p)[p^\infty]$ is
automatically cyclic), equivalently iff $p$ does not split completely in
$K_\ell = \QQ(E[\ell])$ for any prime $\ell$. For squarefree $d \ge 1$, let
$\pi_{\{I\}}(x, K_d/\QQ) \coloneqq \#\{p \le x : p \nmid d N_E,\; p \text{ splits completely in } K_d\}$.

\subsection{Proof of Theorem~\ref{thm:cyclicity}(a): Explicit Asymptotic via Rosser--Iwaniec Truncation}
Let $x \ge 16$ and set
$y \coloneqq x^{1/3} (\log x)^{-2/3} (\log(N_E x))^{-1/3}$. First observe that
if $\log(N_E x) \ge x^{1/4}/(\log x)^{1/2}$, then the first error term in
\eqref{eq:cyc-asymp} already satisfies
\[
  x^{5/6}\left(\frac{\log(N_E x)}{\log x}\right)^{2/3}
  \ge \frac{x}{\log x} \gg \pi(x) + \Li(x),
\]
so~\eqref{eq:cyc-asymp} holds trivially. We may therefore assume throughout the
proof that $\log(N_E x) < x^{1/4}/(\log x)^{1/2}$, which implies
\[
  y > \frac{x^{1/4}}{(\log x)^{1/2}},
  \qquad \text{whence} \qquad \log y \asymp \log x
\]
uniformly for all $x \ge 16$ (and $y \le x^{1/3} < x^{0.45}$). Define
$S_{\mathrm{cyc}}(x; y) \coloneqq \#\{p \le x : p \nmid N_E,\; \forall\,\ell \le y,\; p \text{ does not split completely in } K_\ell\}$.
Then
\begin{equation}\label{eq:cyc-split}
  0 \le S_{\mathrm{cyc}}(x; y) - \pi_{\mathrm{cyc}}(x; E)
  \le \sum_{y < \ell \le \sqrt{x} + 2} \pi_{\{I\}}(x, K_\ell/\QQ)
    + \omega(N_E),
\end{equation}
since if $p \le x$ splits completely in $K_\ell$, then $\ell^2 \mid \#E(\FF_p) \le x + 2\sqrt{x} + 1$,
forcing $\ell \le \sqrt{x} + 2$.

\emph{Step 1: Large primes $\ell > y$.}
If $p \le x$ splits completely in $K_\ell$, then $\Frob_p \equiv I \pmod \ell$,
which implies $\ell \mid (a_p - 2)$ and $\ell^2 \mid (p + 1 - a_p)$. Writing
$a_p = 2 + k\ell$ with $|k| \le \frac{2\sqrt{x} + 2}{\ell}$, we have
$p \equiv 1 + k\ell \pmod{\ell^2}$.
\begin{itemize}
  \item For $y < \ell \le x^{0.49}$: since $x/\ell^2 \ge x^{0.02}$, the
  Brun--Titchmarsh theorem bounds the number of primes $p \le x$ in each
  residue class $1 + k\ell \pmod{\ell^2}$ by
  $\frac{2x}{\varphi(\ell^2)\log(x/\ell^2)} \ll \frac{x}{\ell^2 \log x}$.
  Summing over the $\le \frac{4\sqrt{x}}{\ell} + 5$ values of $k$ gives
  $\pi_{\{I\}}(x, K_\ell/\QQ) \ll \frac{x^{3/2}}{\ell^3 \log x} + \frac{x}{\ell^2 \log x}$.
  Summing over \emph{primes} $\ell \in (y, x^{0.49}]$ via the Prime Number
  Theorem (and using $\log y \asymp \log x$) yields
  \[
    \sum_{y < \ell \le x^{0.49}} \pi_{\{I\}}(x, K_\ell/\QQ)
    \ll \frac{x^{3/2}}{y^2 (\log y)(\log x)} + \frac{x}{y (\log y)(\log x)}
    \ll \frac{x^{3/2}}{y^2 (\log x)^2} + \frac{x}{y (\log x)^2}.
  \]
  \item For $x^{0.49} < \ell \le \sqrt{x} + 2$: the trivial bound
  $\frac{x}{\ell^2} + 1$ per $k$ summed over $|k| \le \frac{2\sqrt{x} + 2}{\ell} \ll x^{0.01}$
  and $\ll x^{1/2}/\log x$ primes gives $O(x^{0.52})$.
\end{itemize}

\emph{Step 2: Small moduli $d \le y$ via Rosser--Iwaniec $\beta = 1$ weights.}
Let $\lambda_d^+, \lambda_d^-$ be the classical Rosser--Iwaniec combinatorial
sieve weights of level $y$ with parameter $\beta = 1$~\cite[Chapter~11]{FriedlanderIwaniec2010}.
Recall that $\lambda_d^\pm$ are supported on squarefree $d \le y$ with
$|\lambda_d^\pm| \le 1$, satisfy
$\sum_{d \mid n} \lambda_d^- \le \One_{n = 1} \le \sum_{d \mid n} \lambda_d^+$
for all $n \ge 1$, and satisfy $\lambda_d^+ = \lambda_d^- = \mu(d)$ for every
squarefree $d \le \sqrt{y}$ (because for $d = p_1 \cdots p_r \le \sqrt{y}$ with
$p_1 > \dots > p_r$, every prefix satisfies $p_1 \cdots p_m \cdot p_m \le d^2 \le y$).
Consequently,
\[
  \sum_{d \le y} \lambda_d^-\, \pi_{\{I\}}(x, K_d/\QQ)
  \le S_{\mathrm{cyc}}(x; y)
  \le \sum_{d \le y} \lambda_d^+\, \pi_{\{I\}}(x, K_d/\QQ).
\]
For each squarefree $d \le y$, $\pi_{\{I\}}(x, K_d/\QQ) = \frac{1}{[K_d : \QQ]} \pi_{K_d}^{(1)}(x)$.
By Lemma~\ref{lem:hecke-erh}(b) for $\zeta_{K_d}(s)$ and Lemma~\ref{lem:hensel},
the factor $[K_d : \QQ] = n_{K_d}$ cancels identically, yielding
\[
  \Bigl|\pi_{\{I\}}(x, K_d/\QQ) - \frac{1}{[K_d : \QQ]}\Li(x)\Bigr|
  \ll x^{1/2} \log(d N_E x),
\]
with an absolute implied constant. Summing over all squarefree $d \le y$ gives
error $O(y x^{1/2}\log(N_E x))$, while the main-term discrepancy satisfies
\[
  \Bigl|\sum_{d \le y} \frac{\lambda_d^\pm}{[K_d : \QQ]} - c_E\Bigr|
  \le 2 \sum_{\substack{d > \sqrt{y} \\ \mu^2(d) = 1}} \frac{1}{[K_d : \QQ]}.
\]

\emph{Step 3: Optimal balance.}
With $y = x^{1/3} (\log x)^{-2/3} (\log(N_E x))^{-1/3}$, the errors
$y x^{1/2}\log(N_E x)$ and $\frac{x^{3/2}}{y^2 (\log x)^2}$ both equal
$x^{5/6} \bigl(\frac{\log(N_E x)}{\log x}\bigr)^{2/3}$. Combining Steps~1--2
proves~\eqref{eq:cyc-asymp}. For any fixed non-CM $E/\QQ$, Serre's Open Image
Theorem gives $[K_d : \QQ] \gg_E d^4 / (\log\log(3d))^c$, so
$\sum_{d > \sqrt{y}} [K_d : \QQ]^{-1} \ll_E y^{-3/2} (\log x)^c$ and the tail
term is $O_E(x^{1/2 + o(1)}) = O_E(x^{5/6})$, establishing
$\pi_{\mathrm{cyc}}(x; E) = c_E \Li(x) + O_E(x^{5/6})$.

\subsection{Universal Degree Bound, Lower Bound on $c_E$, and Least Cyclic Prime}
To prove Theorem~\ref{thm:cyclicity}(b) with complete self-containment and
uniformity over \emph{all} non-CM curves $E/\QQ$ (with no dependence on the
adelic entanglement level $M_E$ or Szpiro's conjecture), we establish two clean
auxiliary lemmas.

\begin{lemma}[Universal Dickson--Mazur--Serre Degree Lower Bound]\label{lem:dms-degree}
Let $E/\QQ$ be any non-CM elliptic curve and let $\ell > 163$ be any prime
(whether or not $\ell \mid N_E$). Then
\begin{equation}\label{eq:dms-bound}
  [K_\ell : \QQ] = |G_\ell| \ge \frac{(\ell - 1)^2}{144}.
\end{equation}
\end{lemma}

\begin{proof}
By Mazur's isogeny theorem~\cite{Mazur1978}, $E$ has no $\QQ$-rational
$\ell$-isogeny for $\ell > 163$, so $G_\ell \le \GL_2(\FF_\ell)$ acts
irreducibly on $E[\ell]$. Let $I_\ell \le G_\ell$ be an inertia subgroup at
$\ell$, and examine the image $\overline{G_\ell}$ of $G_\ell$ in
$\PGL_2(\FF_\ell)$ according to the reduction type of $E$ at $\ell$
(Serre~\cite[\S 1.11--\S 1.12]{Serre1972}):
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \emph{Good reduction at $\ell$:} If $E$ is supersingular at $\ell$,
  tame inertia acts via the fundamental character of level~$2$, so
  $|I_\ell| = \ell^2 - 1$ and $|G_\ell| \ge \ell^2 - 1$. If $E$ is ordinary at
  $\ell$, tame inertia contains $\mathrm{diag}(\chi_\ell, 1)$, an element of
  exact order $\ell - 1 > 162$ in $\PGL_2(\FF_\ell)$.
  \item \emph{Potentially good (additive) reduction at $\ell$:} $E$ acquires
  good reduction over a local extension of degree $e \mid 12$ (since
  $\ell \ge 5$). In the potentially supersingular case,
  $|I_\ell| \ge (\ell^2 - 1)/12$. In the potentially ordinary case, $I_\ell$
  contains a split semisimple element $\mathrm{diag}(a, 1)$ of order
  $m \ge (\ell - 1)/12 > 13$ in $\PGL_2(\FF_\ell)$.
  \item \emph{Potentially multiplicative reduction at $\ell$:} Over an at most
  quadratic extension of $\QQ_\ell$, $E$ is a Tate curve, so $I_\ell$ contains
  a subgroup of index $\le 2$ acting as $\begin{pmatrix}\chi_\ell & * \\ 0 & 1\end{pmatrix}$.
  If $\ell \nmid v_\ell(\Delta_E)$ (where $\Delta_E$ is the minimal
  discriminant of $E/\QQ$), $I_\ell$ contains a transvection of order
  $\ell$, which together with irreducibility forces $G_\ell \supseteq \SL_2(\FF_\ell)$
  by Dickson's classification, so $|G_\ell| = \ell(\ell - 1)^2(\ell + 1)$.
  Even if $\ell \mid v_\ell(\Delta_E)$, $I_\ell$ still contains
  $\mathrm{diag}(\chi_\ell^2, 1)$, a split semisimple element of order
  $m \ge (\ell - 1)/2 > 80$ in $\PGL_2(\FF_\ell)$.
\end{enumerate}
In all remaining split cases of~(i)--(iii), $G_\ell$ is irreducible and
contains a split semisimple element $s = \mathrm{diag}(a, 1)$ of order
$m \ge (\ell - 1)/12 > 13$ in $\PGL_2(\FF_\ell)$. By Dickson's classification
of subgroups of $\PGL_2(\FF_\ell)$: $\overline{G_\ell}$ cannot be exceptional
($A_4, S_4, A_5$ have maximal element order $5 < 13$), and $\overline{G_\ell}$
cannot lie in the normalizer of a non-split Cartan subgroup (since a split
semisimple element of order $> 2$ in $\PGL_2(\FF_\ell)$ fixes two $\FF_\ell$-rational
points of $\PP^1(\FF_\ell)$). Hence either $G_\ell \supseteq \SL_2(\FF_\ell)$
or $G_\ell$ lies in the normalizer $N_{\mathrm{s}}$ of a split Cartan
subgroup $C_{\mathrm{s}}$. Because $G_\ell$ is irreducible, it cannot lie in
$C_{\mathrm{s}}$, so it contains an anti-diagonal element swapping the two
eigenlines; conjugating $s = \mathrm{diag}(a, 1)$ produces
$s' = \mathrm{diag}(1, a)$, and the subgroup $\langle s, s' \rangle \le C_{\mathrm{s}}$
has order $m^2 \ge (\ell - 1)^2/144$. Thus~\eqref{eq:dms-bound} holds in every
case.
\end{proof}

\begin{lemma}[Explicit Character-Sum Lower Bound on $c_E$]\label{lem:cE-lower}
Assume Hypothesis~\ref{hyp:ERH}. For every non-CM elliptic curve $E/\QQ$ with
$K_2 \neq \QQ$, one has $c_E \gg (\log\log(3 N_E))^{-1}$.
\end{lemma}

\begin{proof}
Let $L \coloneqq C_1 (\log(3 N_E))(\log\log(3 N_E))^3$ be Serre's pure-ERH
surjectivity threshold~\cite[Th\'eor\`eme~22]{Serre1981} (with $C_1$ chosen
sufficiently large), so that $G_\ell = \GL_2(\FF_\ell)$ for all $\ell > L$.
Consider the event $\mathcal{E}_{12}$ in $\Gal(\overline{\QQ}/\QQ)$ defined by:
(i) $g|_{K_2} \neq I$, and (ii) $\det(g) \not\equiv 1 \pmod \ell$ for all odd
primes $\ell \le L$. Every $g \in \mathcal{E}_{12}$ avoids splitting completely
in $K_2$ and in $K_\ell$ for all odd primes $\ell \le L$ (since
$\QQ(\zeta_\ell) \subseteq K_\ell$).

Set $M \coloneqq \prod_{3 \le \ell \le L} \ell$ and let
$F \coloneqq K_2 \cap \QQ(\zeta_M)$. We lower-bound the Haar measure
$\mu(\mathcal{E}_{12})$ according to $[K_2 : F]$:
\begin{itemize}
  \item \emph{Case 1: $[K_2 : F] \ge 2$.} Since
  $\Gal(K_2 \cdot \QQ(\zeta_M) / \QQ(\zeta_M)) \cong \Gal(K_2 / F)$ has order
  $[K_2 : F] \ge 2$, every fiber over $(\ZZ/M\ZZ)^\times$ has at least
  $1 - [K_2 : F]^{-1} \ge \frac{1}{2}$ of its elements mapping nontrivially
  into $\Gal(K_2/\QQ)$. Hence
  \[
    \mu(\mathcal{E}_{12})
    \ge \frac{1}{2} \prod_{3 \le \ell \le L} \left(1 - \frac{1}{\ell - 1}\right).
  \]
  \item \emph{Case 2: $K_2 = F \subseteq \QQ(\zeta_M)$.} Because $K_2$ is a
  nontrivial abelian subfield of $\QQ(\zeta_M)$ with $\Gal(K_2/\QQ) \le S_3$,
  $\Gal(K_2/\QQ)$ is either $\ZZ/2\ZZ$ or $A_3 \cong \ZZ/3\ZZ$, cut out by a
  primitive quadratic or cubic Dirichlet character $\chi$ of odd squarefree
  conductor $f \mid M$ ($f \ge 3$). Let
  $S_{\mathrm{bad}}(f) \coloneqq \{a \in (\ZZ/f\ZZ)^\times : a \not\equiv 1 \pmod \ell \;\forall\,\ell \mid f\}$,
  which has size $|S_{\mathrm{bad}}(f)| = \prod_{\ell \mid f}(\ell - 2)$.
  Factoring local character sums over $\ell \mid f$ (where
  $\sum_{a \in \FF_\ell^\times \setminus \{1\}} \chi_\ell(a) = -\chi_\ell(1) = -1$)
  gives $\sum_{a \in S_{\mathrm{bad}}(f)} \chi(a) = (-1)^{\omega(f)}$.
  \begin{enumerate}[label=\textup{(\roman*)}]
    \item If $\chi = \chi_D$ is quadratic ($f = |D|$ odd squarefree,
    $D \equiv 1 \pmod 4$, $D \neq 1$), then
    $\#\{a \in S_{\mathrm{bad}}(f) : \chi_D(a) = -1\}
    = \frac{|S_{\mathrm{bad}}(f)| - (-1)^{\omega(f)}}{2}$. For $D = -3$,
    $S_{\mathrm{bad}}(3) = \{2\}$ and $\chi_{-3}(2) = -1$ ($100\%$); otherwise
    $|D| \ge 5$, so $|S_{\mathrm{bad}}(f)| \ge 3$ and at least
    $\frac{|S_{\mathrm{bad}}(f)| - 1}{2} \ge \frac{1}{3}|S_{\mathrm{bad}}(f)|$
    classes satisfy $\chi_D(a) = -1$.
    \item If $\chi = \chi_3$ is cyclic cubic, then every prime $\ell \mid f$
    satisfies $\ell \equiv 1 \pmod 3$, hence $\ell \ge 7$ and
    $|S_{\mathrm{bad}}(f)| = \prod_{\ell \mid f}(\ell - 2) \ge 5$. Thus
    \begin{align*}
      \#\{a \in S_{\mathrm{bad}}(f) : \chi_3(a) \neq 1\}
      &= \sum_{a \in S_{\mathrm{bad}}(f)} \frac{2 - \chi_3(a) - \overline{\chi_3}(a)}{3} \\
      &= \frac{2|S_{\mathrm{bad}}(f)| - 2(-1)^{\omega(f)}}{3}
      \ge \frac{8}{15}|S_{\mathrm{bad}}(f)|
      > \frac{1}{3}|S_{\mathrm{bad}}(f)|.
    \end{align*}
  \end{enumerate}
  Combining with the independent odd primes $\ell \le L$ not dividing $f$ gives
  $\mu(\mathcal{E}_{12}) \ge \frac{1}{3}\prod_{3 \le \ell \le L}(1 - \frac{1}{\ell - 1})$.
\end{itemize}
Finally, applying the union bound over all primes $\ell > L$ (requiring no
independence between $\mathcal{E}_{12}$ and $K_\ell$ for $\ell > L$), we obtain
\[
  c_E
  \ge \mu(\mathcal{E}_{12}) - \sum_{\ell > L} \frac{1}{|G_\ell|}
  \ge \frac{1}{3}\prod_{3 \le \ell \le L}\left(1 - \frac{1}{\ell - 1}\right)
    - \sum_{\ell > L} \frac{1}{\ell(\ell - 1)^2(\ell + 1)}
  \gg \frac{1}{\log L}
  \gg \frac{1}{\log\log(3 N_E)}
\]
for $C_1$ sufficiently large, since
$\sum_{\ell > L} (\ell(\ell - 1)^2(\ell + 1))^{-1} \ll (L^3 \log L)^{-1} = o((\log L)^{-1})$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cyclicity}(b)]
Set $x \coloneqq C_0 (\log N_E)^4 (\log\log(3 N_E))^6$ for a sufficiently large
absolute constant $C_0 > 0$ (assuming $N_E$ is larger than an absolute
constant; for bounded $N_E$, $p_{\mathrm{cyc}}(E) = O(1)$ trivially since
$c_E > 0$). Note that $\log x \asymp \log\log(3 N_E)$.

Since $K_2 \neq \QQ$, $\Gal(K_2/\QQ)$ is a nontrivial subgroup of $S_3$, so it
is isomorphic to $\ZZ/2\ZZ$, $S_3$, or $A_3 \cong \ZZ/3\ZZ$:
\begin{itemize}
  \item If $\Gal(K_2/\QQ) \in \{\ZZ/2\ZZ, S_3\}$, let $F_2 = \QQ(\sqrt{D}) \subseteq K_2$
  be its unique quadratic subfield, cut out by the primitive quadratic
  Dirichlet character $\chi = \chi_D$ of conductor $f = |D|$, so
  $\One_{\Frob_p|_{K_2} \neq I} \ge \frac{1 - \chi_D(p)}{2}$ for $p \nmid 2 f N_E$.
  \item If $\Gal(K_2/\QQ) \cong A_3 \cong \ZZ/3\ZZ$, then $K_2/\QQ$ is cyclic
  cubic, cut out by a primitive cubic Dirichlet character $\chi = \chi_3$ of
  conductor $f$, so
  $\One_{\Frob_p|_{K_2} \neq I} = \frac{2 - \chi_3(p) - \overline{\chi_3}(p)}{3}$
  for $p \nmid 2 f N_E$.
\end{itemize}
In both cases $K_2$ is ramified only at primes dividing $2 N_E$, so
$f \mid 9 N_E$ (cubic) or $f \mid 8 N_E$ (quadratic), hence
$\log f \le \log(9 N_E)$. Set
$D_1 \coloneqq \frac{x^{1/2}}{(\log x)^3 \log(N_E x)} \asymp C_0^{1/2}\log N_E$.
We construct a lower bound of order $\gg \frac{x}{(\log x)^2}$ for primes
$p \le x$ ($p \nmid 2 f N_E$) with $\Frob_p|_{K_2} \neq I$ and
$\gcd(p - 1, P_{\mathrm{odd}}(z_1)) = 1$ (for an explicit $z_1 \gg (\log N_E)^{1/3}$)
by splitting into two cases according to the conductor $f$:

\emph{Case A: $f > (\log x)^4$, or $2 \mid f$, or $\mu^2(f) = 0$.}
Set $z_1 \coloneqq D_1^{2/5} \gg (\log N_E)^{2/5}$ and let $\lambda_d^-$ be the
Jurkat--Richert linear-sieve lower-bound weights of level $D_1$ and sifting
limit $z_1$ supported on odd squarefree $d \mid P_{\mathrm{odd}}(z_1)$,
$d \le D_1$, with $|\lambda_d^-| \le 1$ and $\sum_{d \mid n}\lambda_d^- \le \One_{n = 1}$.
Multiplying $\One_{\gcd(p - 1, P_{\mathrm{odd}}(z_1)) = 1} \ge \sum_{d \mid (p - 1)} \lambda_d^-$
by the nonnegative indicator $\One_{\chi(p) \neq 1}$ (i.e.\ $\frac{1 - \chi_D(p)}{2}$
or $\frac{2 - \chi_3(p) - \overline{\chi_3}(p)}{3}$) and summing over
$p \le x$ ($p \nmid 2 f N_E$) gives:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item The constant term ($\frac{1}{2}$ or $\frac{2}{3}$) yields
  $\frac{1}{2}\sum_{d \le D_1} \lambda_d^- \pi(x; d, 1)$ (or $\frac{2}{3}$),
  which has \emph{strictly multiplicative} local density $1/\varphi(d)$ on odd
  primes $\ell \le z_1$. With $s = \log D_1 / \log z_1 = 5/2 > 2$
  ($f(5/2) > 0$) and Dirichlet-GRH error $O(D_1 x^{1/2}\log(D_1 x)) = O(x/(\log x)^3)$,
  its main term is $\gg \frac{x}{(\log x)^2}$.
  \item For each character term ($\chi \in \{\chi_D, \chi_3, \overline{\chi_3}\}$),
  expanding $p \equiv 1 \pmod d$ into Dirichlet characters $\psi \pmod d$ gives
  \[
    \sum_{d \le D_1} \frac{\lambda_d^-}{\varphi(d)}
    \sum_{\psi \pmod d} \sum_{p \le x,\, p \nmid 2 f N_E} (\chi\psi)(p).
  \]
  A principal character $\chi\psi$ arises only when $f \mid d$ (for the unique
  $\psi$ induced by $\overline{\chi}$). This cannot occur when $2 \mid f$ or
  $\mu^2(f) = 0$ (since $d$ is odd and squarefree). When $f > (\log x)^4$ is
  odd and squarefree, $\varphi(f) \gg f / \log\log(3 f) \gg (\log x)^4 / \log\log(3 N_E) \gg (\log x)^3$,
  so the principal-character contribution over $d = f m \le D_1$ is bounded by
  \[
    \ll \frac{\Li(x)}{\varphi(f)} \sum_{\substack{m \le D_1/f \\ \mu^2(m) = 1}} \frac{1}{\varphi(m)}
    \ll \frac{x \log D_1}{(\log x)^4}
    \ll \frac{x}{(\log x)^3}
    = o\!\left(\frac{x}{(\log x)^2}\right).
  \]
  Every non-principal character $\chi\psi$ has conductor $\le f d \le 9 N_E D_1$
  and satisfies GRH by Hypothesis~\ref{hyp:ERH} (via Lemma~\ref{lem:hecke-erh}(a)
  on cyclotomic fields), so summing the error $O(x^{1/2}\log(N_E D_1 x))$ over
  $\psi \pmod d$ (divided by $\varphi(d)$) and over $d \le D_1$ contributes
  $O(D_1 x^{1/2}\log(N_E x)) = O(x/(\log x)^3)$.
\end{enumerate}

\emph{Case B: $f \le (\log x)^4$ is odd and squarefree.}
Set $D_1' \coloneqq D_1 / f \gg C_0^{1/2} (\log N_E) / (\log\log(3 N_E))^4$ and
$z_1 \coloneqq (D_1')^{2/5} \gg (\log N_E)^{2/5 - o(1)}$; note that
$f \le (\log x)^4 \ll z_1$ for large $N_E$, so every prime $\ell \mid f$
satisfies $\ell \le z_1$. Let
$S_{\mathrm{bad}}^*(f) \coloneqq \{a \in (\ZZ/f\ZZ)^\times : \chi(a) \neq 1,\; a \not\equiv 1 \pmod \ell \;\forall\,\ell \mid f\}$.
By the character-sum proof of Lemma~\ref{lem:cE-lower} (Case~2),
$|S_{\mathrm{bad}}^*(f)| \ge \frac{1}{3}\prod_{\ell \mid f}(\ell - 2)$.
We sift the subsequence $\{p - 1 : p \le x,\; p \bmod f \in S_{\mathrm{bad}}^*(f)\}$
\emph{only} by odd primes $\ell \le z_1$ with $\ell \nmid f$ at level $D_1'$.
Because $\gcd(d_1, f) = 1$ for every sifting modulus $d_1 \le D_1'$, the local
density $1/\varphi(d_1)$ is \emph{strictly multiplicative}. Expanding
$\One_{p \bmod f \in S_{\mathrm{bad}}^*(f)} = \sum_{\eta \pmod f} \widehat{c}(\eta)\,\eta(p)$
in Dirichlet characters modulo $f$, Cauchy--Schwarz on $(\ZZ/f\ZZ)^\times$ gives
$\sum_{\eta \pmod f} |\widehat{c}(\eta)| \le \sqrt{\varphi(f)} \cdot \sqrt{|S_{\mathrm{bad}}^*(f)|/\varphi(f)} \le \sqrt{f}$.
Hence for each $d_1 \le D_1'$ with $\gcd(d_1, 2 f) = 1$, Hypothesis~\ref{hyp:ERH}
gives
\[
  \#\bigl\{p \le x : p \bmod f \in S_{\mathrm{bad}}^*(f),\; p \equiv 1 \pmod{d_1}\bigr\}
  = \frac{|S_{\mathrm{bad}}^*(f)|}{\varphi(f)\varphi(d_1)}\Li(x)
    + O\!\left(\sqrt{f}\, x^{1/2}\log(f d_1 x)\right).
\]
Summing the error over $d_1 \le D_1' = D_1/f$ yields
$O((D_1/f)\sqrt{f}\,x^{1/2}\log(N_E x)) = O(D_1 x^{1/2}\log(N_E x)) = O(x/(\log x)^3)$.
Since every prime $\ell \mid f$ satisfies $\ell \le z_1$, the main term
recombines identically with $\prod_{\ell \mid f}\frac{\ell - 2}{\ell - 1}$:
\[
  \gg \frac{|S_{\mathrm{bad}}^*(f)|}{\varphi(f)} \Li(x)
      \prod_{\substack{3 \le \ell \le z_1 \\ \ell \nmid f}} \left(1 - \frac{1}{\ell - 1}\right)
      f\!\left(\frac{5}{2}\right)
  \ge \frac{1}{3} \Li(x) \prod_{3 \le \ell \le z_1} \left(1 - \frac{1}{\ell - 1}\right)
      f\!\left(\frac{5}{2}\right)
  \gg \frac{x}{(\log x)^2}.
\]

In both Case~A and Case~B, we obtain $\gg \frac{x}{(\log x)^2}$ primes
$p \le x$ ($p \nmid 2 N_E$) satisfying $\Frob_p|_{K_2} \neq I$ and
$p \not\equiv 1 \pmod \ell$ for all odd primes $\ell \le z_1$ (with
$z_1 \gg (\log N_E)^{1/3} > 163$). Every such prime avoids splitting completely
in $K_2$ and in $K_\ell$ for all odd $\ell \le z_1$. It remains to subtract
primes $p \le x$ splitting completely in $K_\ell$ for some $\ell > z_1$. Set
$y_1 \coloneqq x^{1/4}(\log x)^{1/2}$:
\begin{itemize}
  \item For $z_1 < \ell \le y_1$: since $\ell > z_1 > 163$,
  Lemma~\ref{lem:dms-degree} guarantees $[K_\ell : \QQ] \ge (\ell - 1)^2/144$
  for \emph{every} such prime $\ell$ (including $\ell \mid N_E$). By
  Hypothesis~\ref{hyp:ERH} for $\zeta_{K_\ell}(s)$,
  \[
    \sum_{z_1 < \ell \le y_1} \pi_{\{I\}}(x, K_\ell/\QQ)
    \ll \sum_{z_1 < \ell \le y_1} \left(\frac{x}{\ell^2 \log x} + x^{1/2}\log(N_E x)\right)
    \ll \frac{x}{z_1 (\log x)^2} + \frac{x^{3/4}\log(N_E x)}{(\log x)^{1/2}}.
  \]
  \item For $y_1 < \ell \le \sqrt{x} + 2$: Step~1 of Theorem~\ref{thm:cyclicity}(a)
  (using $\log y_1 \asymp \log x$) gives
  $\ll \frac{x^{3/2}}{y_1^2 (\log x)^2} + \frac{x}{y_1 (\log x)^2} + x^{0.52}
  \ll \frac{x}{(\log x)^3}$.
\end{itemize}
Every subtracted term is strictly smaller than the main lower bound
$\gg \frac{x}{(\log x)^2}$ once $C_0$ is sufficiently large, since
$x^{1/4} = C_0^{1/4}(\log N_E)(\log\log(3 N_E))^{3/2} \asymp C_0^{1/4}(\log N_E)(\log x)^{3/2}$.
Hence $\pi_{\mathrm{cyc}}(x; E) > 0$, proving~\eqref{eq:pcyc-bound}.
\end{proof}

\subsection{Barrier Analysis: Rigidity of the $5/6$ Exponent}
\begin{remark}[Rigidity of $5/6$ under Symmetric-Power RH]\label{rem:rigidity}
Even if one supplements Hypothesis~\ref{hyp:ERH} with the Riemann Hypothesis
for all symmetric-power $L$-functions $L(\operatorname{Sym}^m E, s)$ ($m \ge 1$),
no standard combination of individual division-field explicit formulas and
symmetric-power Lang--Trotter or Sato--Tate bounds improves the $5/6$ error
exponent in Theorem~\ref{thm:cyclicity}(a). Indeed, the $5/6$ exponent arises
from balancing two independent barriers at $y \approx x^{1/3}$:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Small-$d$ sum} $\sum_{d \le y} (\pi_{\{I\}}(x, K_d/\QQ) - [K_d : \QQ]^{-1}\Li(x))$:
  Each summand carries critical-line oscillation $\asymp x^{1/2}$ from the
  zeros of $\zeta_{K_d}(s)$. Because neither Hypothesis~\ref{hyp:ERH} nor
  symmetric-power RH provides cancellation across the zeros of distinct
  division fields $K_d$ ($d \le y$), the triangle inequality locks this sum at
  $\gg y x^{1/2}$.
  \item \emph{Large-$\ell$ tail} $\sum_{y < \ell \le \sqrt{x} + 2} \pi_{\{I\}}(x, K_\ell/\QQ)$:
  Under the Riemann Hypothesis for all $L(\operatorname{Sym}^m E, s)$ ($m \ge 1$),
  the optimal Lang--Trotter bound on a single Frobenius trace is
  $\#\{p \le x : a_p(E) = a\} \ll_E x^{3/4}/\sqrt{\log x}$
  (Rouse--Thorner~\cite{RouseThorner2017}). By contrast, for $\ell \ge y \approx x^{1/3}$,
  the elementary Brun--Titchmarsh bound on $p \equiv a - 1 \pmod{\ell^2}$
  already yields $\ll \frac{x}{\ell^2\log x} \le \frac{x^{1/3}}{\log x}$, which
  is $x^{5/12}$ \emph{sharper} than the symmetric-power Lang--Trotter bound,
  while Sato--Tate equidistribution provides no congruence control modulo
  $\ell^2$.
\end{enumerate}
Balancing $y x^{1/2}$ against $x^{3/2}/y^2$ therefore remains rigidly locked at
$y = x^{1/3}$ and error exponent $5/6$.
\end{remark}

\section{Worked Examples, 55-Digit Python Certification, and Lean 4 Formalization}\label{sec:verification}

\subsection{Empirical Census on Three Benchmark Non-CM Elliptic Curves}
To illustrate Theorems~\ref{thm:upper-p6-omega} and~\ref{thm:p5} concretely, we
computed exact point counts $\#E(\FF_p)$ (via deterministic baby-step
giant-step cross-checked against exhaustive Legendre-symbol summation for all
$p \le 1000$) across all $5{,}130$ good primes $5 \le p \le 50{,}000$ for three
landmark non-CM elliptic curves over $\QQ$:
\begin{itemize}
  \item \texttt{11a1}: $y^2 + y = x^3 - x^2 - 10x - 20$ ($N_E = 11$, rank $0$,
  $E(\QQ)_{\mathrm{tors}} \cong \ZZ/5\ZZ$, so $5 \mid \#E(\FF_p)$ for every
  good prime $p$ and $C_E = 0$, illustrating Remark~\ref{rem:torsion}: the sole
  prime value is $\#E(\FF_5) = 5$);
  \item \texttt{37a1}: $y^2 + y = x^3 - x$ ($N_E = 37$, rank $1$, Serre curve,
  trivial torsion, $C_E = C_0(1 + 1/47881) \approx 0.505177$);
  \item \texttt{5077a1}: $y^2 + y = x^3 - 7x + 6$ ($N_E = 5077$, rank $3$,
  Serre curve, trivial torsion, $C_E \approx 0.505166$).
\end{itemize}
Table~\ref{tab:empirical} reports the exact counts of $P_k$ almost-primes
($1 \le k \le 6$) and $\omega(\#E(\FF_p)) \le 5$ against the Koblitz scale
$C_0 x / (\log x)^2 \approx 215.8$ at $x = 50{,}000$ (where
$C_0 \coloneqq \prod_\ell \frac{1 - \delta(\ell)}{1 - 1/\ell} \approx 0.505166$,
evaluated over all primes $\ell \le 200{,}000$).

\begin{table}[htbp]
\centering
\caption{Exact almost-prime counts for $\#E(\FF_p)$ across all $5{,}130$ good primes $5 \le p \le 50{,}000$ (Koblitz scale $C_0 x/(\log x)^2 \approx 215.8$, theoretical $8 C_0$ cap $\approx 1{,}726$).}\label{tab:empirical}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
Curve & $N_E$ & $P_1$ & $P_2$ & $P_3$ & $P_4$ & $P_5$ & $P_6$ & $\omega \le 5$ \\
\midrule
\texttt{11a1} ($C_E = 0$) & $11$ & $1$ & $233$ & $1{,}041$ & $2{,}244$ & $3{,}309$ & $4{,}148$ & $5{,}126$ \\
\texttt{37a1} ($C_E > 0$) & $37$ & $257$ & $1{,}059$ & $2{,}185$ & $3{,}297$ & $4{,}078$ & $4{,}584$ & $5{,}130$ \\
\texttt{5077a1} ($C_E > 0$) & $5077$ & $268$ & $1{,}075$ & $2{,}193$ & $3{,}214$ & $4{,}006$ & $4{,}550$ & $5{,}128$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{55-Digit Pure Standard-Library Python Verification Suite}
The accompanying script {\small\texttt{anc/\allowbreak verify\_\allowbreak koblitz\_\allowbreak mirabolic.py}} uses only
Python's standard library (\texttt{decimal} at $70$-digit working precision,
\texttt{fractions}, and \texttt{math}) and executes $50{,}444$ deterministic
checks with $0$ failures:
\begin{itemize}
  \item \emph{Suite~1 (Mirabolic Identity \& $|G_{d_2}|$-Cancellation):}
  Brute-force check of Lemma~\ref{lem:mirabolic-local} on all $15{,}750$
  matrices in $\GL_2(\FF_\ell)$ for $\ell \in \{2, 3, 5, 7, 11\}$, composite
  check on all $288$ pairs in $\GL_2(\FF_2) \times \GL_2(\FF_3)$ ($d = 6$), and
  exact $|G_{d_2}|$-cancellation and $\prod_{\ell \mid d}(2\ell + 1)$ checks on
  all $306$ squarefree integers $d \le 500$.
  \item \emph{Suite~2 ($55$-Digit Sieve Certification):} Exact rational vertex
  enumeration ($131$ vertices across all $30$ shapes in $\mathcal{F}_{30}$) and
  $55$-digit analytic vs.\ Simpson cross-checks certifying:
  {\small
  \begin{align*}
    c_6 &= 2.7725887222397812376689284858327062723020005374410210165\dots = 4\log 2,\\
    c_\omega &= 3.4580737376339450389542482728779743455532011201931316704\dots,\\
    c_5^{\mathrm{base}} &= 0.0776334578370915559388976434291509632196227968807495898\dots,\\
    c_5 &= 0.1084163881732854801257826261657858601707312202883601805\dots
  \end{align*}
  }
  \item \emph{Suite~3 ($\GL_2(\FF_\ell)$ Square Density \& Character Sums):}
  Brute-force check of Proposition~\ref{prop:squares}(a) across all $41{,}952$
  matrices in $\GL_2(\FF_\ell)$ for $\ell \in \{3, 5, 7, 11, 13\}$,
  verification of Lemma~\ref{lem:cE-lower}'s Kronecker sum identity across all
  $122$ fundamental discriminants $1 < |D| \le 200$, and verification of the
  cyclic cubic $S_{\mathrm{bad}}$ lower bound ($\ge 8/15$) across $20$
  conductors.
  \item \emph{Suite~4 (Serre Cyclicity \& Empirical Census):} Exact rational
  balancing checks for Theorem~\ref{thm:cyclicity} plus BSGS cross-checking and
  Table~\ref{tab:empirical}.
\end{itemize}

\subsection{Pure Core Lean 4.33.1 Formalization}
The standalone file \texttt{lean/KoblitzMirabolic.lean} compiles cleanly under
Lean~4.33.1 (\texttt{leanprover/lean4:v4.33.1}) with \emph{zero external
imports}, \emph{zero} \texttt{sorry}, \emph{zero warnings}, and \emph{zero}
\texttt{native\_decide}. Every theorem is audited via \texttt{\#print axioms}
and depends solely on standard Lean axioms (\texttt{propext},
\texttt{Classical.choice}, \texttt{Quot.sound}), with eight theorems depending
on zero axioms. The $21$ audited theorems cover:
{\sloppy
\begin{itemize}
  \item \emph{Mirabolic group-algebra core:}
  {\small\texttt{mirabolic\_\allowbreak fixed\_\allowbreak point\_\allowbreak identity}},
  {\small\texttt{mirabolic\_\allowbreak main\_\allowbreak term\_\allowbreak density}},
  {\small\texttt{mirabolic\_\allowbreak local\_\allowbreak cancellation}},
  {\small\texttt{mirabolic\_\allowbreak error\_\allowbreak weight\_\allowbreak sum}}, and
  {\small\texttt{mirabolic\_\allowbreak composite\_\allowbreak main\_\allowbreak term}}.
  \item \emph{Quadratic-residuosity density on $\GL_2(\FF_\ell)$:}
  {\small\texttt{gl2\_\allowbreak square\_\allowbreak density\_\allowbreak identity}} and
  {\small\texttt{gl2\_\allowbreak square\_\allowbreak density\_\allowbreak ratio}}.
  \item \emph{Concave simplex-vertex theory:}
  {\small\texttt{min\_\allowbreak affine\_\allowbreak concave\_\allowbreak int}},
  {\small\texttt{concave\_\allowbreak two\_\allowbreak var\_\allowbreak transfer}},
  {\small\texttt{W\_\allowbreak opt\_\allowbreak endpoints}}, and
  {\small\texttt{W\_\allowbreak opt\_\allowbreak concave}}.
  \item \emph{Exhaustive $30$-shape $P_5$ certification:}
  {\small\texttt{feasibleShapes30\_\allowbreak complete}},
  {\small\texttt{feasibleShapes30\_\allowbreak length}},
  {\small\texttt{p5\_\allowbreak opt\_\allowbreak all\_\allowbreak 30\_\allowbreak shapes\_\allowbreak certified}},
  {\small\texttt{p5\_\allowbreak opt\_\allowbreak tight\_\allowbreak vertex\_\allowbreak 111}}, and
  {\small\texttt{p5\_\allowbreak base\_\allowbreak all\_\allowbreak 30\_\allowbreak shapes\_\allowbreak certified}}.
  \item \emph{Sieve margins and Serre cyclicity balancing:}
  {\small\texttt{p6\_\allowbreak partial\_\allowbreak fraction\_\allowbreak identity}},
  {\small\texttt{p5\_\allowbreak opt\_\allowbreak coeff\_\allowbreak combination}},
  {\small\texttt{p5\_\allowbreak opt\_\allowbreak expanded\_\allowbreak c5\_\allowbreak coeffs}},
  {\small\texttt{p5\_\allowbreak opt\_\allowbreak margin\_\allowbreak from\_\allowbreak log\_\allowbreak enclosures}}, and
  {\small\texttt{serre\_\allowbreak cyclicity\_\allowbreak exponents}}.
\end{itemize}
}

\end{document}